\documentclass[12pt,a4paper,oneside]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=32mm,headheight=16pt,headsep=20pt,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm,booktabs}
\usepackage{xcolor,microtype,fancyhdr}
\usepackage{enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{HTML}{103953}
\definecolor{accent}{HTML}{006C68}
\definecolor{rust}{HTML}{96361E}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Sharp relative heat asymptotics for three-dimensional Navier-Stokes flow},pdfauthor={},pdfsubject={Partial differential equations},pdfkeywords={Navier-Stokes equations, heat semigroup, relative decay, complete monotonicity}}
\pdftrailerid{}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\definecolor{grey}{HTML}{3A515B}
\newcommand{\R}{\mathbb R}

\newcommand{\Dt}{\partial_t}
\newcommand{\B}{\mathcal B}

\newcommand{\eu}{\mathrm e}

\newcommand{\dif}{\,\mathrm d}
\newcommand{\eref}[1]{\eqref{eq:#1}}
\newcommand{\thm}[1]{Theorem~\ref{thm:#1}}
\newcommand{\secn}[1]{Section~\ref{sec:#1}}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]

\setlist{itemsep=3pt,topsep=5pt}
\begin{document}
\thispagestyle{plain}
\noindent\textcolor{accent}{\small\bfseries PARTIAL DIFFERENTIAL EQUATIONS}\par
\vspace{1.2em}
{\raggedright\noindent\color{ink}\LARGE\bfseries Sharp relative heat asymptotics for three-dimensional Navier--Stokes flow\par}
\vspace{1.2em}
\noindent\textcolor{accent}{\rule{\linewidth}{0.75pt}}
\begin{abstract}
For each unforced finite-energy Leray--Hopf solution on $\R^3$ we construct a free heat trajectory that approximates the solution to relative error $o(t^{-1/4})$ in every homogeneous Sobolev norm of nonnegative order. Each error is divided by the norm of the comparison trajectory at the same order and time. We prove the corresponding results for time derivatives and derivatives of the energies. A single datum works throughout. The power is optimal even if the choice of heat trajectory is unrestricted. Conversely any nonzero solenoidal $L^2$ profile occurs for arbitrarily small regular data.

We integrate each Fourier interaction from zero or from infinity, choosing the direction by two recursively defined frequency scales. A probability measure on the leaves of each interaction tree controls derivative losses by its entropy. After an analytic change of the small data, the relative estimates hold even for spectra with arbitrarily large gaps.

The scalar energy laws are classified by completely monotone functions without an atom at the bottom of their representing measure. Although every nonzero tail has strictly log-convex energy, the next Hankel positivity condition can fail arbitrarily late for a single small solution.
\end{abstract}


\smallskip
\noindent{\small\textit{Provenance.} AI systems developed the arguments and wrote the text under human direction. No human authorship or independent verification is claimed.}
\newpage
\tableofcontents
\section[Main results]{The relative approximation problem}\label{sec:results}
Consider unforced incompressible flow of viscosity one in $\R^3$,
\begin{equation}\label{eq:NS}
  \Dt u=\Delta u+\mathcal D(u\otimes u),\qquad
  \mathcal D=-\mathbb P\operatorname{div},\qquad
  \operatorname{div}u=0 ,
\end{equation}
where $\mathbb P$ is the Leray projection. We use real velocities and write $H_t=\exp(t\Delta)$, $|D|=(-\Delta)^{1/2}$ and $S_t$ for the regular solution map where it exists. Our convention for energy is $E(t)=\|u(t)\|_2^2$, with no factor of one half.

The long-time comparison of $u$ with a heat flow presents a difficulty even when the solution is arbitrarily small. The heat evolution of its initial datum may decay very fast while the nonlinear term has produced slowly decaying low frequencies. Conversely an interaction involving two high frequencies may nearly cancel an existing low-frequency component. To capture both possibilities, we choose a new heat datum using the nonlinear solution. We ask for an approximation that remains meaningful no matter how rapidly the resulting comparison function decays.

\subsection{A common datum and the cost of differentiation}
For a divergence-free $g\in L^2(\R^3)$ put
\[
 M_j(t;g)=\||D|^jH_tg\|_2,\qquad j\ge0,\quad t>0.
\]
This is strictly positive for all $t,j$ when $g\ne0$. In particular, the next statement has a genuine denominator even for fields carried by very narrow annuli.

\begin{theorem}[Relative heat approximation]\label{thm:main}
For every finite-energy Leray--Hopf solution $u$ of~\eqref{eq:NS} there exists a single real solenoidal $g\in L^2$ with bounded Fourier support such that, simultaneously for every real $s\ge0$ and integer $k\ge0$,
\begin{equation}\label{eq:b1}
\begin{aligned}
\||D|^s\partial_t^k(u(t)-H_tg)\|_2
   &\le o(t^{-1/4})\,\||D|^{s+2k}H_tg\|_2,\\
(-1)^k\frac{d^k}{dt^k}\||D|^s u(t)\|_2^2
   &=2^k\||D|^{s+k}H_tg\|_2^2(1+o(t^{-1/4})).
\end{aligned}
\end{equation}

For an eventually zero solution use $g=0$. The estimates hold on the regular tail and make no assumption about earlier regularity. Moreover, there is an absolute $c>0$ such that in the whole range

\begin{equation}\label{eq:b2}
s+2k\le c\,\frac{\log t}{\log\log t}
\end{equation}

both relative errors are $O_u(t^{-1/8})$ uniformly for large $t$.
\end{theorem}
The first statement at $k=0$, $s=0,1$ is already useful. In particular, putting $F(t)=\|H_tg\|_2^2$, we get
\[
 E(t)=F(t)(1+o(t^{-1/4})),\qquad
 \|\nabla u(t)\|_2^2=-\tfrac12 F'(t)(1+o(t^{-1/4})).
\]
Differentiation of the first asymptotic would not justify the second. One reason for tracking each norm separately is that $\|H_t g\|_2/\|\nabla H_tg\|_2$ need have no fixed power law.

\begin{theorem}[Prescription]\label{thm:inverse}
Conversely any prescribed nonzero real solenoidal $g\in L^2$ can serve in \eref{b1} and \eref{b2} for a global regular solution with arbitrarily small $H^4$ datum. The prescribed profile need not have bounded Fourier support. If its spectrum reaches zero, the datum can instead approximate any fixed global regular $H^4$ datum arbitrarily closely in $H^4$ while agreeing with it exactly on any prescribed bounded region.

\end{theorem}
The spectrum reaches zero if $\widehat g$ has positive $L^2$ mass on every ball about the origin. The agreement concerns initial velocities only. We may impose a finite number of additional regular constraints, as specified in \secn{inverse}.

\begin{theorem}[Scalar classification]\label{thm:scalar}
Let $F$ be a nonzero completely monotone function on $(0,\infty)$, so $(-1)^j F^{(j)}\ge0$ for all integers $j\ge0$. Write $F(t)=\int e^{-t\lambda}\,d\mu(\lambda)$ for its Bernstein representation. A global regular solution exists with

\begin{equation}\label{eq:b3}
(-1)^k\frac{d^k}{dt^k}\||D|^s u(t)\|_2^2
=(1+o(t^{-1/4}))\,2^{-s}
\int_{[0,\infty)} \lambda^{s+k}e^{-t\lambda}\,d\mu(\lambda)
\end{equation}

for all $s,k$ above if and only if $F$ is not asymptotic to $C e^{-bt}$ for any $C>0$, $b\ge0$. Again the error is $O(t^{-1/8})$ uniformly in \eref{b2}. Every Leray--Hopf solution not eventually zero admits such an $F$. Thus the entire hierarchy of fractional Sobolev energies and all their derivatives has a simultaneous classification, even for a proposed law with singular spectral measure.

\end{theorem}
Here $\lambda^0=1$ also at zero. We will in fact produce a compactly supported integrable density approximating the representing measure in all the needed moments. The relation between the two theorems is easiest to see for absolutely continuous measures. If $g$ is the profile in \thm{main}, take $\mu$ to be the image of $|\widehat g(\xi)|^2\dif\xi$ under $\xi\mapsto 2|\xi|^2$. Then
\[
2^{-s}\int\lambda^{s+k}\eu^{-t\lambda}\dif\mu(\lambda)
  = 2^k M_{s+k}(t;g)^2 .
\]

\subsection{Optimality and exact sign information}
The rate appearing in \thm{main} is universal in the sense that all flows have the indicated little-oh estimate. The next assertion rules out even a very slow uniform improvement by a time-dependent factor.

\begin{theorem}[Sharpness]\label{thm:sharp}
Given any positive function $\rho(t)\to0$, there is a global regular solution with arbitrarily small $H^4$ datum for which, for every $s\ge0$ and integer $k\ge0$, the relative velocity estimate at that order cannot hold with error $O(t^{-1/4}\rho(t))$ for any nonzero $L^2$ heat datum. In particular a single solution rules out every exponent greater than $1/4$.
\end{theorem}

A heat energy is completely monotone. In \thm{main} the derivatives of the energy have the corresponding alternating signs for each finite number of orders on a sufficiently late nonzero tail. Whether this conclusion is uniform in all orders is a different issue. For an integer $m\ge1$ write
\[
 \mathcal H_m(t)=\big[(-1)^{i+j}E^{(i+j)}(t)\big]_{0\le i,j<m}.
\]
These are positive semidefinite for a completely monotone energy by the moment representation.
\begin{theorem}[Hankel matrices]\label{thm:hankel}
Every solution which is not eventually zero has strictly positive definite $\mathcal H_2$ at all sufficiently large times. There is a global regular solution with arbitrarily small $H^4$ datum for which $\mathcal H_3$ fails positive semidefiniteness at arbitrarily late times. Its energy is completely monotone on no tail.
\end{theorem}

We prove the positive assertion by an estimate adapted to the width of a Fourier shell. Near one sphere the leading determinant is very small, so entrywise relative errors would not suffice. The negative assertion uses six narrowing frequency packets and a fourth-degree polynomial which vanishes twice at both linear energy rates.

\subsection{Normalized observations}
Theorems~\ref{thm:power} and~\ref{thm:windows} concern normalization by $E(T)$, with observation at $T\tau$. Regular variation, the limiting scaled dissipation and a gamma law for the scaled squared frequency are equivalent. Without regular variation, a residual set of global regular data realizes every normalized completely monotone function as a subsequential energy limit along any one prescribed unbounded set of times. One may keep the data on a fixed ball unchanged. This distinguishes the possible limits along a sequence from the possible equivalents on the full tail. Proposition~\ref{prop:discrepancy} gives an example in the other direction, where even the decay rates of the initial and effective heat flows differ exponentially.
\subsection{What the data determine}
Here and below a regular $H^m$ solution means a strong solution continuous with values in $H^m$ from its initial time and smooth at later times. We use the Leray--Hopf convention in \secn{weak}. Every assertion about a given weak solution applies to that particular continuation. The analysis concerns its late regular evolution. No claim about earlier regularity or uniqueness at singular times is required.

Two features of the comparison should be stressed.
\begin{enumerate}
\item The heat datum $g$ is not unique. Changing it at squared frequencies separated above its spectral bottom leaves the conclusion unchanged. We will produce a particular analytic map of sufficiently small data before making the final truncation. It simultaneously rectifies all sets defined by exponential thresholds, as explained in \secn{threshold}.
\item An estimate at a smaller heat time does not solve the relative problem. For example, if $g$ is supported in squared frequencies $[b,b+\delta]$ with $0<\delta<b$, then
\[
 \frac{\|H_{t/2}g\|_2}{\|H_tg\|_2}
 \ \ge\ \exp((b-\delta)t/2).
\]
A loss of a time factor cannot in general be paid for by a power of $t$. Even profiles with spectral bottom zero can give extremely poor comparisons between the two times.
\end{enumerate}
\section[Earlier results and method]{Earlier results and the role of the effective datum}\label{sec:context}

\subsection{Large time decay in the whole space}
The starting point is the finite-energy theory of Leray and Hopf \cite{Leray,Hopf}. For regular solutions we use semigroup methods in the tradition of Fujita--Kato and Kato \cite{FK,Kato}. The transfer to a prescribed weak solution uses weak--strong uniqueness, for which we recall the energy argument in the regularity class needed here. See also \cite{Prodi,Serrin}. The whole-space energy decay problem is classical. We refer to Masuda, Schonbek, Kajikiya--Miyakawa and Wiegner \cite{Masuda,Sch85,KM,Wiegner} for qualitative and quantitative aspects. We include our late-time restart explicitly. It gives ordinary qualitative decay at the same time as the smallness needed for inversion.

In quantitative decay theory one natural input is information on the Fourier mass of the \emph{initial} datum near the origin. The decay character and related two-sided conditions give precise algebraic estimates in appropriate ranges \cite{NSchar,Brandchar}. Higher derivatives can inherit decay estimates from lower-order assumptions \cite{SW}. Here the object on the right side of the estimate is itself a function of the entire datum, or of a late restart. We do not give a new way of reading off the nonlinear decay from the original low frequencies alone.

If spatial moments exist, the coefficients of a large-time expansion can include information about the stress integrated along the flow. See \cite{FM,MS,Miya} for asymptotic profiles and decay conditions and \cite{Brandsp} for the role of cancellations under rotational symmetry. A separate method is to apply an external force that cancels low-frequency contributions \cite{BO,BO2}. We impose no spatial moment and use no force. The rapid decay examples constructed here choose initial velocities in an analytic submanifold of a Sobolev space. Such a choice does not generally preserve spatial localization. In particular the examples do not contradict lower bounds that require a nonvanishing moment or an anisotropic stress condition.

\subsection{Normal forms and a whole-space frequency rule}
The normalization theory of Foias and Saut \cite{FS} is a model for organizing the possible asymptotic behaviours by a nonlinear change of data in a setting with discrete spectrum. We work with continuous spectrum. The analogy is most direct for the nested analytic sets of \secn{threshold}. A second motivation is the order of preparation used for a different evolution problem in \cite[Sections 3--4]{OpenAI}. We take no theorem about singular solutions as an input.

An interaction with leaf frequencies $\eta,\zeta$ has input rate
$\sigma=|\eta|^2+|\zeta|^2$ and output rate $\lambda=|\eta+\zeta|^2$. The usual time integral for the quadratic term contains
\[
 \frac{\eu^{-\lambda t}-\eu^{-\sigma t}}{\sigma-\lambda}.
\]
Where $\lambda$ is very small the homogeneous term may eventually dominate both inputs. Cancelling it by an appropriate value at zero leaves $-\eu^{-\sigma t}/(\sigma-\lambda)$. Making this correction indiscriminately would introduce a small divisor near $\sigma=\lambda$. Instead we make it only when the output is slower than a chosen threshold below $\sigma$.

The construction has to work after an arbitrary number of such choices. The frequency of an internal vertex can be tiny when one of the leaves below it has a large frequency. Consequently, its output frequency alone is not the appropriate variable for making the next choice. The time rule uses a separate positive label. An output may be much smaller than its label, but we retain a bound on how much larger it can be. This one-sided estimate is central to the treatment of derivatives.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1.04cm,y=1cm,>=Latex]
\draw[thick,->,ink] (0,0)--(12,0) node[right]{$\lambda$};
\fill[accent!10] (0,0.12) rectangle (4,1.1);
\fill[ink!10] (4,0.12) rectangle (9,1.1);
\fill[rust!10] (9,0.12) rectangle (11.9,1.1);
\node[accent] at (2,.62){$\infty\longrightarrow t$};
\node[ink] at (6.5,.62){$0\longrightarrow t$};
\node[rust] at (10.4,.62){$0\longrightarrow t$};
\foreach \x/\v in {0/0,4/\theta,9/{2r^2}}{\draw (\x,.13)--(\x,-.13)node[below]{$\v$};}
\draw[<->,ink](0,1.45)--(9,1.45)node[midway,above]{$a_v^2=\theta$};
\draw[<->,ink](9,1.45)--(11.9,1.45)node[midway,above]{$a_v^2=r^2$};
\end{tikzpicture}
\caption{Time boundary and squared label at one internal vertex, with child labels $r\ge q$. The first division chooses the boundary and the second sets the weight used at the next interaction. The diagram is schematic.}\label{fig:choice}
\end{figure}

\subsection{Guide to the estimates}
Three distinct losses have to be controlled.
\begin{enumerate}
\item Each time integral and the differentiated product together cost the inverse of the smaller child label. The product of all these factors is bounded by the product of reciprocal leaf frequencies times one root label. This suggests the Fourier norm used by Lei and Lin \cite{LeiLin}.
\item Recovering an output derivative from a leaf can be expensive when the scales differ. We assign the leaves probabilities and bound the accumulated logarithmic loss by their entropy. The resulting dependence on the number of leaves is polynomial for fixed derivative order.
\item When all scales are comparable, a tree can have essentially the heat rate of one leaf. The remaining time gain then comes from the volume of an output shell of width $1/t$ in squared frequency. A discrete convolution between input and output shells gives the estimate without changing the heat time.
\end{enumerate}
The derivative theorem uses this weighted construction throughout. In the appendix we give a second proof for the two basic orders that uses the smallest original leaf at every vertex. Its simple critical estimates explain the mechanism without the entropy argument. It defines a different coordinate map, and we will distinguish the two.

\section[Fourier and energy estimates]{Fourier conventions and energy estimates}\label{sec:weak}
\subsection{Spaces and operators}
The Fourier transform is unitary, with forward phase $-ix\cdot\xi$. Thus the transform of a product is $(2\pi)^{-3/2}$ times the convolution of transforms. Write
\[
 \mathbb P(\xi)=I-\frac{\xi\otimes\xi}{|\xi|^2}\quad(\xi\ne0),\qquad
 \B(v,w)=\mathcal D(v\otimes w).
\]
The tensor is ordered so that the unprojected divergence has components $\sum_j\partial_j(v_iw_j)$. In particular
\begin{equation}\label{eq:B}
 \widehat{\B(v,w)}(\xi)=
 \frac{-i}{(2\pi)^{3/2}}\,\mathbb P(\xi)
 \int \widehat v(\eta)(\xi\cdot\widehat w(\xi-\eta))\dif\eta .
\end{equation}
All terms in a Fourier expansion may have complex values. We use the ordinary bilinear product in this identity. The energy uses the Hermitian pairing instead. Values of multipliers on null sets do not affect any assertion.

The space $H^m=H^m(\R^3)$ has weight $\langle\xi\rangle^m=(1+|\xi|^2)^{m/2}$. The subscript $\sigma$ denotes the real solenoidal subspace. We use the Sobolev inequalities $\dot H^1\hookrightarrow L^6$ and $\dot H^{1/2}\hookrightarrow L^3$, including their dual forms \cite{Stein}. Every homogeneous norm of nonnegative order used for a field is applied to an $L^2$ field. Negative norms below are understood by duality.

\subsection{Positive Fourier estimates}
We distinguish a weighted Fourier norm $[A]_s$ and the ordinary $L^p$ norm. A Fourier envelope is simply a measurable nonnegative majorant of a Fourier transform.
Write $[A]_s=\||\xi|^s A(\xi)\|_2$ for nonnegative Fourier envelopes. For physical velocity fields $h$, the unadorned norm $\|h\|_2$ always means $L^2$. For two Fourier envelopes put

\begin{equation*}
K(A,B)(\xi)=|\xi|^{-1}(A*B)(\xi).
\end{equation*}

We will use the inequalities

\begin{equation}\label{eq:a2}
[K(A,B)]_s\le C[A]_s[B]_{1/2}
\qquad(s=0,1/2,1).
\end{equation}

Indeed take inverse Fourier transforms $a,b$ of the envelopes. For $s=0$ use $L^{6/5}\hookrightarrow\dot H^{-1}$ and $a\in L^2,b\in L^3$. For $s=1/2$ use $L^{3/2}\hookrightarrow\dot H^{-1/2}$ and $a,b\in L^3$. For $s=1$ use $a\in L^6,b\in L^3$. All follow by Sobolev embedding, first by approximation. The two inputs can be exchanged. The analogous bound with $H^4$ on all three factors follows from \eref{a2} at zero by distributing $\langle\xi\rangle^4$ over the convolution, bounding it by a constant times the sum of the two input weights.

For example, on restricting the input to truncated annuli one can take the inverse transforms in the spaces used above, prove the asserted estimates by Plancherel and duality, and then use monotone convergence of the positive majorants.

The second Fourier estimate uses an integrable reciprocal frequency weight. For $h\in H^1$ set
\begin{equation}\label{eq:b4}
A(h)=\int_{\mathbb R^3}|\widehat h(\eta)|\,|\eta|^{-1}d\eta
\le C\|h\|_2^{1/2}\|\nabla h\|_2^{1/2}.
\end{equation}

Split at radius $R$ and apply Cauchy--Schwarz with weights $|\eta|^{-1}$ inside and $|\eta|^{-2}$ outside. Optimization gives \eref{b4}.

More explicitly,
\[
 \int_{|\eta|\le R}\frac{|\widehat h|}{|\eta|}
 \le (4\pi R)^{1/2}\|h\|_2,\qquad
 \int_{|\eta|> R}\frac{|\widehat h|}{|\eta|}
 \le (4\pi/R)^{1/2}\|\nabla h\|_2.
\]
For $h\ne0$ take $R=\|\nabla h\|_2/\|h\|_2$.

\subsection{Solution class and local dependence}
A Leray--Hopf solution here is a distributional solution with solenoidal test fields, weakly continuous into $L^2_\sigma$, in
\[
 L^\infty(0,\infty;L^2)\cap L^2(0,\infty;\dot H^1)
\]
with finite-energy initial value and satisfying
\begin{equation}\label{eq:weak}
 \|u(t)\|_2^2+2\int_a^t\|\nabla u(\tau)\|_2^2\dif\tau
 \le \|u(a)\|_2^2
\end{equation}
for $a=0$ and almost every $a>0$, for all $t\ge a$. An almost-everywhere version in $t$ suffices by weak lower semicontinuity. Call such $a$ admissible. At an admissible $a$, weak continuity and the energy inequality imply strong right continuity in $L^2$.

Regular solutions used below solve the mild equation
\begin{equation}\label{eq:mild}
 w(t)=H_tf+\int_0^t H_{t-\tau}\B(w(\tau),w(\tau))\dif\tau .
\end{equation}
On an interval of length $\ell\le1$, for solenoidal $v,w$ the estimate
\[
 \|\B(v,w)\|_{\dot H^{-1/2}}\le C\|(w\cdot\nabla)v\|_{3/2}
 \le C\|w\|_{H^1}\|v\|_{H^1}
\]
and the heat multiplier bound from $\dot H^{-1/2}$ into $H^1$ give a bilinear operator of norm at most $C\ell^{1/4}$ on $C([0,\ell];H^1_\sigma)$. Indeed the heat multiplier costs at most $C(t-\tau)^{-3/4}$. Contraction gives uniqueness and local existence, with continuation while the $H^1$ norm stays bounded. In $H^4$ one instead uses the Banach algebra estimate and one derivative of heat smoothing with cost $C(t-\tau)^{-1/2}$. Both constructions are real analytic in the initial datum locally, by the analytic implicit function theorem applied to the contraction. In particular along a fixed global regular $H^4$ solution the time-$T$ map is analytic and locally Lipschitz for each fixed $T$. Subdivision into finitely many intervals justifies the same claim on the path space through time $T$.

For completeness, local positive-time smoothing follows by using the $H^1$ bound in $\dot H^{-1/2}$ and a heat multiplier with output $H^{1+\beta}$ for $0<\beta<1/2$. On a later compact interval the two factors now have improved regularity. One can repeat the improvement using the multiplication estimate
\[
 \|vw\|_{H^{2a-3/2-\epsilon}}\lesssim_{a,\epsilon}
   \|v\|_{H^a}\|w\|_{H^a}\qquad(1\le a<3/2)
\]
with $0<\epsilon<1/4$, obtained by Cauchy--Schwarz in the Fourier convolution. In fact
$\int\langle\eta\rangle^{-2a}\langle\xi-\eta\rangle^{-2a}\dif\eta
 \lesssim_a\langle\xi\rangle^{3-4a}$
by splitting into the two half-radius balls, the comparable remainder and the outer region. The strict improvement passes $3/2$ after finitely many steps, choosing intermediate exponents distinct from the endpoint. The algebra estimate above $3/2$ and iteration give all higher orders. Time differentiability then follows from the equation.

\section[The profile coordinates]{Weighted frequency labels and the profile coordinates}\label{sec:chart}

For this section $h$ is the profile variable. The physical initial velocity will be $\mathcal W(h)$. We construct the full flow $U(h,t)$ and the initial-value map at the same time. The identity to be proved is
\[
 U(h,t)=S_t(\mathcal W(h)),\qquad
 \mathcal W(0)=0,\qquad D\mathcal W(0)=I .
\]
A tree with a single leaf represents the heat flow. Every tree of higher degree contributes to $U$, and some of these terms also contribute at $t=0$.

\subsection{Time integrals before convolution}
Use ordered full binary trees. A leaf of frequency $\eta_i$ contributes $e^{-t\rho_i^2}\widehat h(\eta_i)$, where $\rho_i=|\eta_i|$, and has label $\rho_i$. A vertex of $n_v$ leaves has output frequency $\xi_v$ equal to the sum of its leaf frequencies. Keep all leaf frequencies fixed during the recursion. At an internal vertex let $r\ge q$ be the two child labels, ordering ties arbitrarily. This ordering is for the estimates and the time rule only. Keep the given order for the tensor product of the children and apply the Fourier multiplier of $\mathcal D$ to it, including the normalization of convolution. Call this integrand $G(\tau)$. Write $\lambda=|\xi_v|^2$ and set

\begin{equation*}
\delta=\frac{q}{8r},\qquad
\theta=(1-\delta)r^2+\delta q^2.
\end{equation*}

Zero leaf frequencies are a null set. The output and its label $a_v$ are

\begin{equation}\label{eq:b5}
V_v(t)=
\begin{cases}
-\int_t^\infty e^{\lambda(\tau-t)}G(\tau)\,d\tau & \lambda<\theta,\\
\int_0^t e^{-\lambda(t-\tau)}G(\tau)\,d\tau & \lambda\ge\theta ,
\end{cases}
\qquad
a_v^2=
\begin{cases}
\theta &\lambda<2r^2,\\
r^2 &\lambda\ge2r^2.
\end{cases}
\end{equation}

In particular $q\le a_v\le r$, $a_v\ge\sqrt{7/8}\,r$ and

\begin{equation}\label{eq:b6}
|\xi_v|\le n_v a_v.
\end{equation}

Indeed for $\lambda<2r^2$ use $n_v\ge2$. In the other case sum the two child bounds.

Here $G$ at a parent is exactly the operation in \eqref{eq:B} without the frequency integral. For an ordered tree $\mathcal T$ with $n$ leaves we integrate only at the end, writing
\[
 \widehat U_{\mathcal T}(t,\xi)=
 \int_{(\R^3)^{n-1}}
    V_{\mathrm{root}}(t;\eta_1,\ldots,\eta_{n-1},
               \xi-\textstyle\sum_{i<n}\eta_i)
       \dif\eta_1\cdots\dif\eta_{n-1}.
\]
In particular the labels are functions of the original leaf frequencies, and a parent need not be a multiplier of only its two child output frequencies. At an equality of child labels the choice of ordering has no effect on the integral rule. Where a total frequency vanishes we may set the corresponding multiplier to zero.

\begin{lemma}[Single interaction]\label{lem:node}
Suppose the child envelopes are $B_1 e^{-tr^2}$ and $B_2 e^{-tq^2}$. Then

\begin{equation}\label{eq:b7}
|V_v(t)|\le \frac{C}{q} B_1 B_2 e^{-ta_v^2-tD_v},
\qquad
D_v=
\begin{cases}
\tfrac12\min(\lambda-\theta,r^2+q^2-\theta)& \theta\le\lambda<2r^2,\\
q^2/2 & \text{otherwise}.
\end{cases}
\end{equation}

\end{lemma}
\begin{proof}
The key denominator is $r^2+q^2-\theta=q^2+\delta(r^2-q^2)\ge rq/8$. For the backward integral the actual denominator is even larger and the output decays at rate $r^2+q^2$. In the middle range, remove $e^{-\theta t}$ and split the remaining two scalar rates in half. One pair of halves gives $e^{-tD_v}$ and the other pair integrates to at most $16/(rq)$. In both ranges the multiplier costs at most $C r$. In the last range, after removing $e^{-tr^2}$ the remaining rates are $\lambda-r^2\ge\lambda/2$ and $q^2$. Splitting in half gives the asserted extra decay and an integral bounded by $4/\lambda$ before the multiplier $C\sqrt\lambda$.

To see explicitly why the two integrals have the same denominator scale, put $\sigma=r^2+q^2$. For $\lambda<\theta$ the scalar integral against $\eu^{-\sigma\tau}$ has absolute value $\eu^{-\sigma t}/(\sigma-\lambda)$. For $\theta\le\lambda<2r^2$ it is bounded by
\[
 \eu^{-t(\theta+D_v)}
 \int_0^t\exp(-(\sigma-\theta)\tau/2)\dif\tau .
\]
Here we used the half of the other exponential with rate $(\lambda-\theta)/2$ only to extract $D_v$. The resulting estimate stays bounded at $\lambda=\sigma$ where the exact forward integral is $t\eu^{-\sigma t}$.
\end{proof}

\subsection{The absolute envelope}
Let $a$ be the root label, $D$ its extra rate, $n$ the leaf count and $\xi$ the output. Use the extra rate only at the root. Since $1/q\le C a_v/(rq)$, all internal labels cancel in the product of the bounds. Thus for $n\ge2$ the root contribution before integration is bounded by

\begin{equation}\label{eq:b8}
C^n a\,e^{-t(a^2+D)}
\prod_{i=1}^n\frac{|\widehat h(\eta_i)|}{\rho_i}.
\end{equation}

Indeed the product of parent-to-child ratios is exactly
\[
 \prod_{v\text{ internal}}\frac{a_v}{a_{v_L}a_{v_R}}
   =\frac{a}{\rho_1\cdots\rho_n}.
\]
Each occurrence of $1/q$ costs at most $\sqrt{8/7}$ times its ratio. Keeping $D$ only at the root is important. No ancestor estimate will assume that a child retains the extra rate of its own interaction.

\subsection{Convergence}

Integrate over $\sum\eta_i=\xi$ by convolution and sum over ordered trees, including the single leaf. Denote the result by $U(h,t)$. In norm $\dot H^s$ for $s=0,1,4$, one may use $a\le\max\rho_i$ and $|\xi|\le n\max\rho_i$ in \eref{b8}. Put the largest leaf in Fourier $L^2$ after canceling its denominator and place all others in Fourier $L^1$. Young's inequality gives a bound $C^n n^{s+1}\|h\|_{\dot H^s} A(h)^{n-1}$. It also bounds the envelope with absolute values taken before integration and supremum over time. There are at most $4^{n-1}$ ordered trees. This proves convergence and continuity by domination for small $H^1$ data, and also convergence in $H^4$ for small $H^4$ data. The bounds for separate input fields follow by the same sum over choices of largest leaf. The resulting map is analytic near zero.

In detail, the degree $n$ estimate for separate inputs $h_i$ is
\begin{equation}\label{eq:multi}
 C^n n^s\sum_{i=1}^n\|h_i\|_{\dot H^s}
                       \prod_{j\ne i}A(h_j).
\end{equation}
One partitions into regions on which a specified leaf has maximal modulus, applies the pointwise estimate, then drops the region restriction before taking convolution norms. This argument is valid for any fixed $s\ge0$ for which the right side is finite. At zero time and on $H^4$ use $s=0,4$. Taking the supremum of the absolute integrands before frequency integration gives the same bound. It implies continuity by dominated convergence in frequency and uniform convergence over the trees. At positive time the inequality
\[
 |\xi|^j\eu^{-ta^2}\le n^j a^j\eu^{-ta^2}\le C_j n^j t^{-j/2}
\]
gives the corresponding higher-order continuity on compact positive intervals.

\subsection{Removing the time boundary at the root}
For fixed leaf frequencies, both integrals have distributional time derivative $-\lambda V_v+G$. More explicitly, in the backward case
\[
 -\int_t^\infty\eu^{\lambda(\tau-t)}G(\tau)\dif\tau
 =
 -\eu^{-\lambda t}\int_0^\infty\eu^{\lambda\tau}G(\tau)\dif\tau+
 \int_0^t\eu^{-\lambda(t-\tau)}G(\tau)\dif\tau .
\]
Each term is well defined by the strict denominator gap. The first term is precisely the freely evolved initial value.
Both lines of \eref{b5} satisfy the forward integral identity with their actual value at zero. Using that identity at the root removes all frequency-dependent decisions there. Summing its forward terms pairs every two ordered child trees exactly once. This gives the ordinary mild equation with datum

\begin{equation*}
\mathcal W(h)=U(h,0)=h+O(\|h\|_{H^1}^2).
\end{equation*}

For absolute convergence of the forward terms separately, integrate their child envelopes without time weights, using the root factor $C/|\xi|$ from the ordinary heat integral. The estimate
$\||\xi|^{-1}(A*B)\|_2\lesssim\|A\|_2\||\xi|^{1/2}B\|_2$
follows from $\dot H^{1/2}\hookrightarrow L^3$ and $L^{6/5}\hookrightarrow\dot H^{-1}$ applied to the inverse transforms. With one output derivative use $L^6\cdot L^3\subset L^2$. This justifies pairing and rearrangement in $H^1$. Reality and solenoidality are preserved. The inverse function theorem yields the local analytic inverse $\mathcal V$ on $H^1_\sigma$ and on $H^4_\sigma$. Local uniqueness identifies this evolution with the usual strong flow, as in \secn{weak}. Smoothness for positive time follows also from \eref{b6} and \eref{b8} by absorbing fixed powers of $|\xi|$ into the exponential at a polynomial cost in $n$.

Thus the freedom in the rule only affects the choice of initial value. Analyticity of the inverse is local. If an $H^4$ datum lies in a sufficiently small $H^4$ inverse neighborhood, its $H^4$ inverse lies in the $H^1$ injectivity neighborhood by continuity. Hence the two inverses agree there.

\begin{remark}[How much of a tree is corrected]
At degree two a backward choice forces a frequency below the larger input radius. For equal input radii $\rho$ it is made exactly when $|\eta+\zeta|<\rho$. At larger degrees one cannot replace the child labels by their output frequencies in this description. A nearly cancelling pair can contribute to a child with tiny output but retain a label near one. Its integral is then small for a reason that would be missed by looking only at its output.
\end{remark}

\section[Entropy and separation]{Entropy of the leaf weights and separation of rates}\label{sec:entropy}
The estimate \eqref{eq:multi} put a derivative on a largest leaf after forgetting the time weights. To get a \emph{relative} bound the selected leaf must carry a heat factor as well. A largest leaf alone need not be suitable. The following calculation preserves both powers and exponentials.

\subsection{A probability distribution on leaves}
At every branch put probability $p=q/(4r)$ on the smaller child and $1-p$ on the larger, irrespective of the choice of integral. Denote the resulting probabilities of reaching vertices by $P_v$ and of reaching leaves by $w_i$. The extra factor two over $\delta$ builds in a margin. We have

\begin{equation}\label{eq:b9}
a\le n\prod_i\rho_i^{w_i},\qquad
a^2=\sum_i w_i\rho_i^2+\Gamma,\qquad
\Gamma\ge\sum_{v\ {\rm internal}} P_v\,\frac{q_v}{8r_v}(r_v^2-q_v^2).
\end{equation}

Here $r_v,q_v$ are the two child labels at $v$. The second statement follows by telescoping the discrepancy at each vertex. For the first, the excess of $\log a_v$ over the weighted mean of the two child logarithms is at most

\begin{equation*}
p\log(r/q)\le -p\log p-(1-p)\log(1-p).
\end{equation*}

After multiplication by $P_v$ the sum on the right is exactly $-\sum_i w_i\log w_i\le\log n$, by expanding each leaf probability as a product. This proves \eref{b9}.

More precisely, if $v_L,v_R$ are ordered by decreasing label, then
\[
 P_v a_v^2-P_{v_L}a_{v_L}^2-P_{v_R}a_{v_R}^2
 \ \ge\ P_v(p_v-\delta_v)(r_v^2-q_v^2).
\]
The difference $p_v-\delta_v$ is exactly $q_v/(8r_v)$. For the logarithmic estimate, writing $H(p)=-p\log p-(1-p)\log(1-p)$, we have
\[
 \sum_{v\text{ internal}} P_v H(p_v)
  =\sum_{i=1}^n w_i\sum_{e\text{ on path to }i}
                      \log(1/p_e),
\]
where $p_e$ denotes the corresponding transition probability. Each path contributes $\log(1/w_i)$ and Jensen's inequality gives the claimed upper bound. No lower bound on the least leaf probability is needed here.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[every node/.style={font=\small},>=Latex]
\draw[thick,ink] (0,0)--(-2.5,-1.35) node[midway,above,sloped]{$1-p$};
\draw[thick,ink] (0,0)--(2.5,-1.35) node[midway,above,sloped]{$p$};
\draw[thick,ink] (-2.5,-1.35)--(-4.35,-2.65)node[midway,above,sloped]{$1-p_L$};
\draw[thick,ink] (-2.5,-1.35)--(-.65,-2.65)node[midway,above,sloped]{$p_L$};
\draw[thick,ink] (2.5,-1.35)--(.65,-2.65)node[midway,above,sloped]{$1-p_R$};
\draw[thick,ink] (2.5,-1.35)--(4.35,-2.65)node[midway,above,sloped]{$p_R$};
\foreach \x/\y/\v in {0/0/a,-2.5/-1.35/r,2.5/-1.35/q,-4.35/-2.65/\rho_1,-.65/-2.65/\rho_2,.65/-2.65/\rho_3,4.35/-2.65/\rho_4}
\node[draw=accent,circle,fill=white,inner sep=3pt]at(\x,\y){$\v$};
\end{tikzpicture}
\caption{Weights at two successive levels. For example $w_2=(1-p)p_L$. The children have been sorted for the probability calculation alone.}\label{fig:entropy}
\end{figure}

\subsection{The separation dichotomy}
\begin{lemma}\label{lem:dichotomy}
Put $m=\min_i\rho_i^2$, $M=\max_i\rho_i^2$ and $\lambda=|\xi|^2$. For an absolute $0<c_0<1$ the following dichotomy holds.

\begin{itemize}\item Outside the range $M\le2m$, $m/2\le\lambda\le4m$ we have $\Gamma+D\ge c_0^n m$.
\item Inside that range $\Gamma+D\ge c_0^n|\lambda-\rho_i^2|$ for every $i$.\end{itemize}

\end{lemma}
\begin{proof}
Indeed, if a branch has $q/r\le1/2$, take a shallowest such branch. Its probability is at least $8^{-n}$ and its summand in \eref{b9} is at least a constant times $8^{-n}m$. Otherwise every branch probability is at least $8^{-n}$ and every $q/(8r)$ is at least $1/16$. The sum of the squared child differences $r_v^2-q_v^2$ bounds $M-m$ up to a factor two by following the paths from the root to the extreme leaves. In the comparable range $M\le2m$, the first kind of branch cannot occur. There $\lambda<m/2$ or $\lambda>4m$ gives $D\ge m/2$. For $\lambda$ between these endpoints, either $D\ge m/2$ or the middle case of \eref{b7} bounds $D$ below by a constant times $|\lambda-\theta|$, since $r^2+q^2-\theta\ge m$. Now $\theta\in[m,M]$. This proves the claims after decreasing $c_0$.

In detail, in the case $q/r\le1/2$ one has
$q(r^2-q^2)/(8r)\ge 3qr/32\ge3m/32$.
In the other case each change of squared label along an edge is bounded by the difference of the squared child labels at the corresponding branch. Following both extreme paths counts a branch at most twice. This proves $M-m\le 2\sum_v(r_v^2-q_v^2)$. In the comparable range the second term in the minimum defining $D$ is at least $m$ and $|\lambda-\theta|\le 3m$ in the middle case. These estimates give the asserted constants uniformly in $n\ge2$.
\end{proof}

\subsection{Extracting a heat term}
Write $M_s(t)=\||D|^s H_t h\|_2$, and set

\begin{equation*}
A_i(\eta)=|\eta|^s e^{-t|\eta|^2}|\widehat h(\eta)|,\qquad
B(\eta)=|\widehat h(\eta)|/|\eta|.
\end{equation*}

From \eref{b6}, \eref{b8}, \eref{b9} and weighted arithmetic-geometric means, the absolute integrand with the output factor $|\xi|^s$ is bounded by

\begin{equation}\label{eq:b10}
C^n n^{2s+1} e^{-t(\Gamma+D)}
\sum_i A_i(\eta_i)\prod_{j\ne i} B(\eta_j).
\end{equation}

Indeed $|\xi|^s a\le n^s a^{s+1}$ and the weighted geometric mean of $\rho_i^{s+1}e^{-t\rho_i^2}$ is at most the sum of these quantities. The probabilities depend on the frequencies, so we discard them only after this pointwise step.

The precise arithmetic-geometric mean step is
\[
 a^{s+1}\eu^{-ta^2}
 \le n^{s+1}\eu^{-t\Gamma}
    \sum_i w_i\rho_i^{s+1}\eu^{-t\rho_i^2}.
\]
There is no loss involving $s$ in the constant raised to the power $n$. In particular we will not need to shrink the admissible ball of $h$ separately at every derivative order.

\section[Relative estimates]{Relative estimates at the original heat time}\label{sec:relative}

\begin{proposition}\label{prop:tree}
Fix an ordered tree with $n\ge2$ leaves and $h\in H^1_\sigma$. For every $t>0$ and $s\ge0$ its contribution in $\dot H^s$ is bounded by
\begin{equation}\label{eq:b11}
C_1^n n^{2s+4}t^{-1/4} M_s(t)\|h\|_2 A(h)^{n-2}
\end{equation}

with $C_1$ independent of $s\ge0$. For each fixed tree and fixed $s$ the factor $t^{-1/4}$ may be replaced by $o(t^{-1/4})$ as $t\to\infty$ for fixed nonzero $h$. The constants exponential in the leaf count below are always independent of $s$.

\end{proposition}
\begin{proof}
We treat one summand in \eref{b10} and use the dichotomy of Lemma~\ref{lem:dichotomy}. The convolution is taken only after all pointwise bounds depending on the frequencies are made. Restrictions can be removed from a nonnegative integrand at any subsequent step.

\textbf{Outside the comparable range.} Put $\gamma=c_0^n$ and choose a leaf $j$ attaining the minimum. If $j\ne i$ absorb the exponential in \eref{b10} into that leaf. Its Fourier $L^1$ norm is bounded by

\begin{equation*}
\int e^{-\gamma t|\eta|^2} B(\eta)\,d\eta
\le C(\gamma t)^{-1/4}\|h\|_2.
\end{equation*}

This follows by Cauchy--Schwarz in dimension three and is little-oh at fixed $n$ by first restricting $\widehat h$ to a small ball and then using exponential decay on its complement. Put $A_i$ in $L^2$ and the remaining leaves in $L^1$.

If $j=i$, choose any other leaf $l$. Transfer its denominator to $i$ using $1/\rho_l\le1/\rho_i$. Now $|\widehat h(\eta_l)|$ is in $L^2$ and $A_i(\eta_i)e^{-\gamma t\rho_i^2}/\rho_i$ costs $C(\gamma t)^{-1/4} M_s(t)$ in $L^1$. For little-oh, on $\rho_l\le\epsilon$ use the small $L^2$ norm of $\widehat h$ there. On $\rho_l>\epsilon$ keep the denominator at $l$ instead, at cost $\epsilon^{-1}$. The $L^1$ norm of $A_i e^{-\gamma t\rho_i^2}$ is at most $C(\gamma t)^{-3/4}M_s(t)$. This handles both cases by Young's convolution inequality.

The two alternatives show explicitly where the small factor is obtained. For example in the second case the estimate without the reciprocal weight follows from
\[
 \|\eu^{-\gamma t|\cdot|^2}\|_{L^2(\R^3)}
   =(\pi/(2\gamma t))^{3/4}.
\]
At fixed $n$, first take the upper limit in $t$ after dividing the bound by $t^{-1/4} M_s(t)$, and then take $\epsilon\downarrow0$. There is no division by the mass on the small ball.

\textbf{Inside the comparable range.} For $t\lambda<1$ all leaves have $\rho_j^2\le4/t$. Choose any leaf other than $i$ and use the $L^1$ norm of $B$ on this ball, at most $Ct^{-1/4}$ times the $L^2$ norm of $\widehat h$ there. Otherwise take shells

\begin{equation*}
k\le t\lambda<k+1,\quad k\ge1,\qquad
j\le t\rho_i^2<j+1,\quad j\ge0 .
\end{equation*}

On them $e^{-t(\Gamma+D)}\le e^\gamma e^{-\gamma|k-j|}$. Denote the $L^2$ norm of $A_i$ on its shell by $a_j$. Choose another leaf $l$. Since $\rho_l^2\ge\lambda/4$, the $L^2$ cost of $B$ there is at most $2\sqrt{t/k}\,\|h\|_2$. The other $n-2$ leaves cost $A(h)$ each in $L^1$. The convolution is now bounded pointwise by the two $L^2$ norms times the $L^1$ norms. Multiplying by the square root of the output shell volume, at most $Ct^{-3/4} k^{1/4}$, gives a bound apart from the prefactor and sum in \eref{b10} of

\begin{equation*}
Ct^{-1/4} k^{-1/4}\|h\|_2 A(h)^{n-2}
\sum_{j\ge0}e^{-\gamma|k-j|}a_j .
\end{equation*}

Square-sum over $k$ by discrete Young's inequality. The kernel costs only $O(\gamma^{-1})$, and $\sum_j a_j^2=M_s(t)^2$. On shells $k\ge K$ we gain $K^{-1/4}$, while for $k<K$ the second leaf is confined to $\rho_l^2\le4K/t$ and supplies a vanishing $L^2$ norm. This proves the fixed-tree improvement and \eref{b11}.

For the shell-volume estimate used above, the volume is exactly
\[
 \frac{4\pi}{3}t^{-3/2}((k+1)^{3/2}-k^{3/2})
     \le C t^{-3/2} k^{1/2}\quad(k\ge1).
\]
On a given output shell, restricting the second input to radii at least $\sqrt{k/(4t)}$ is independent of the output point within the shell. This allows the two $L^2$ norms in the pointwise convolution bound to be taken before integrating the output. The same observation applies to the additional upper cutoff on the finitely many shells $k<K$. For example, the norm of the finite-shell contribution divided by $t^{-1/4}M_s(t)$ is bounded, at fixed $n,s,h$, by
\[
 C_{n,s,h}\left(\int_{|\eta|^2\le4K/t}|\widehat h(\eta)|^2\dif\eta\right)^{1/2}.
\]
The complementary normalized bound is $C_{n,s,h}K^{-1/4}$. Taking the limits in that order proves the assertion even when $M_s(t)$ tends to zero exponentially fast.

There are at most $n$ choices of a minimum leaf and $n$ choices of the heat leaf. The powers $\gamma^{-1},\gamma^{-1/4},\gamma^{-3/4}$ used in the bounds are all at most exponential in $n$. Together with the prefactor in \eref{b10} this proves \eref{b11}.
\end{proof}

\subsection{Summation on a common neighborhood}
Taking the initial ball small enough, the tree count and the exponential constants can be absorbed by a geometric factor. For every $s\ge0$ we obtain

\begin{equation}\label{eq:b12}
\||D|^s(U(h,t)-H_t h)\|_2
\le C\|h\|_2\, t^{-1/4}
\exp(C(s+1)\log(s+2))\,M_s(t).
\end{equation}

Indeed $\sum_{n\ge2}2^{-n} n^{2s+4}$ has the indicated growth by reserving half the geometric factor and maximizing the remainder. Dominated convergence gives little-oh for fixed $s$.

For a direct estimate take $\omega=(\log 2)/2$. For $d\ge1$,
\[
 \sum_{n\ge2} 2^{-n}n^d
 \le \sum_{n\ge2}\eu^{-\omega n}
       \left(\frac{d}{\mathrm e\,\omega}\right)^d.
\]
Here the right side is obtained by maximizing $x^d\eu^{-\omega x}$ over $x>0$. Use $d=2s+4$. For each fixed $s$ the majorant is summable even after division by $t^{-1/4}M_s(t)$, which justifies the little-oh assertion without interchanging the order and the large-time limit.

\section[Time derivatives]{Time derivatives and differentiated energies}\label{sec:time}
Write $u=U(h,t)$ for now. We have $A(u)=o(t^{-1/4})$ by \eref{b4}, \eref{b12} at orders zero and one, and $\||D|H_t h\|_2\le Ct^{-1/2}\|h\|_2$ with $\|H_t h\|_2\to0$.

This uses $\|u(t)\|_2=o(1)$ as well as $\|\nabla u(t)\|_2=O_h(t^{-1/2})$. Formula \eref{b4} then gives the desired little-oh for $A(u)$ without relying on an estimate at a time smaller than $t$.

\begin{lemma}[Pointwise-in-time bounds]\label{lem:time}
Repeated differentiation by the equation gives the bounds, for $k\ge1$,

\begin{equation}\label{eq:b13}
\begin{aligned}
\||D|^s(\partial_t^k u-\Delta^k u)\|_2
&\le C_{s,k}\||D|^{s+2k}u\|_2\sum_{p=3}^{k+2} A(u)^{p-2},\\
\left|\frac{d^k}{dt^k}\||D|^s u\|_2^2-
(-2)^k\||D|^{s+k}u\|_2^2\right|
&\le C_{s,k}\||D|^{s+k}u\|_2^2\sum_{p=3}^{k+2} A(u)^{p-2},
\end{aligned}
\end{equation}

where $C_{s,k}\le\exp(C(s+k+1)\log(s+k+2))$.

\end{lemma}
\begin{proof}
For the first line, each nonlinear term with $m$ inputs, $2\le m\le k+1$, has total degree $s+2k-(m-1)$ in frequencies. Each linear replacement costs two derivatives, and a quadratic replacement adds one input and costs one derivative. Every intermediate frequency is a sum of input frequencies. With $R$ the largest input magnitude, bound each multiplier by its degree power of $mR$, up to a fixed factor per step from the projections and normalization. Assign $R^{s+2k}$ to one largest input and one reciprocal frequency to each other input, an upper bound since their magnitudes are at most $R$. Young's inequality gives the estimate with $p=m+1$.

For the second line start from the two factors of the energy. Purely linear replacements give the displayed leading term. In each remaining term the $p$ frequencies sum to zero, and the total degree is $2(s+k)-(p-2)$. The second largest magnitude is at least $R/(p-1)$. Thus one can assign $s+k$ derivatives to each of the two largest inputs and an inverse frequency to each remaining one, at an additional cost $(p-1)^{s+k}$. Use $L^2$ on the largest two and Fourier $L^1$ on the rest. At each step there are at most $2(k+2)$ choices of input and replacement. The multiplier bounds, these choices and the choices of largest frequencies together give the asserted growth. The estimates apply to the smooth positive-time flow by Sobolev approximation. In particular we have avoided comparing products of heat norms at different orders with the square of the middle norm, which can be arbitrarily smaller.

Here are details on the use of the frequency constraint. At a fixed time with a smooth solution, differentiating an expression replaces a leaf $u$ by one of $\Delta u$ and $\B(u,u)$. In a velocity expression after $k$ replacements, exactly $m-1$ replacements are bilinear if $m$ factors remain. In an energy expression exactly $p-2$ are bilinear. A projection contributes at most one in operator norm, including when it intervenes at an internal frequency much smaller than the inputs. The positive order derivatives are bounded using sums of the leaf radii, so no inverse power of such a small internal frequency occurs.

For the energy let $R=\rho_1\ge\rho_2\ge\cdots\ge\rho_p$ in a sector sorted by size. The inequality being used is
\begin{align*}
 R^{2(s+k)-(p-2)}
 &\le (p-1)^{s+k}\,\rho_1^{s+k}\rho_2^{s+k}
                    \prod_{i=3}^p\rho_i^{-1}.
\end{align*}
For fixed remaining frequencies, the first and second frequencies are integrated under one vector sum constraint. Cauchy--Schwarz with translation and reflection gives the square of a single norm. One only needs to select the first two largest indices, rather than sort the remaining inputs. Extending the integration to the full hyperplane after the pointwise estimate costs at most $p(p-1)$ for the choices of these two indices. All terms are absolutely integrable by the resulting bounds. One may justify the Fourier identities first for smooth rapidly decreasing spatial fields by applying the multilinear operations at a fixed time, then using high Sobolev approximation. The approximants need not be solutions since the substitutions have already been made.
\end{proof}

\begin{remark}
Dividing the product of the norm at derivative order $s$ and the norm at derivative order $s+2k$ by the square at order $s+k$ can give an arbitrarily large ratio. Consider two very narrow annuli of radii $1,R$ with squared masses approximately $1,R^{-2(s+k)}$ at the comparison time. The middle squared norm stays bounded, while the product grows as $R^k$ for $k>0$. For any finite $R$ such heat data at the comparison time can be arranged by a bounded inverse multiplier. The two large frequencies in the proof of Lemma~\ref{lem:time} prevent this loss.
\end{remark}

\subsection{Uniform range of orders}
Combining \eref{b12} and \eref{b13} proves \eref{b1} for $u=U(h,t)$, $g=h$. In \eref{b2} choose the absolute constant $c$ small enough that the exponential factors in \eref{b12} and \eref{b13} at all needed orders are bounded by $t^{1/8}$ for large $t$. Each estimate then has relative error $O_u(t^{-1/8})$, and the successive relative comparisons multiply. This proves the uniform statement.

To make the dependence explicit, write $r=s+2k$ and increase $C_*$ until the order constants in both estimates are at most
\[
 \exp(C_*(r+1)\log(r+2)).
\]
The sum of powers of $A(u)$ is at most $2A(u)$ for large times. For $r\le c\log t/\log\log t$ the logarithm above is bounded by $2C_*c\log t$ when $t$ is sufficiently large. Choose $c<1/(16C_*)$. In the energy formula the division by $2^k$ only decreases the nonlinear error. The leading velocity comparison uses
\[
 \||D|^s\Delta^k(u-H_th)\|_2
     =\||D|^{s+2k}(u-H_th)\|_2 .
\]
These arguments remain valid on any smaller fixed ball about zero in the original chart.

\section[The weak-solution restart]{From a regular chart to arbitrary Leray--Hopf solutions}\label{sec:restart}

\subsection{Getting inside the chart}
We include the restart argument to specify the weak-solution scope. The energy inequality gives arbitrarily late admissible restart times with $f=u(T_0)\in H^1$ and $\|\nabla f\|_2$ arbitrarily small. Thus $\|f\|_{\dot H^{1/2}}$ is small by interpolation, even if its $L^2$ norm is large.

To see directly that the restart becomes small in $H^1$, use the ordinary forward mild equation with the Fourier envelope

\begin{equation*}
A(\xi)=\operatorname*{ess\,sup}_{t\ge0} e^{\sqrt t|\xi|}|\widehat w(t,\xi)|.
\end{equation*}

The forward bilinear term is again bounded by $CK$ on these envelopes. Indeed $\sqrt t\le\sqrt\tau+\sqrt{t-\tau}$ and the triangle inequality distribute the earlier weight to the two inputs. The excess exponential is absorbed by half the heat decay since $e^{z-z^2/2}$ is bounded on $z\ge0$. Integration of the remaining heat factor gives $C/|\xi|$ after the multiplier. The free heat term has envelope bounded by $C|\widehat f|$. By \eref{a2} the Picard series converges in all three envelope norms when $\|f\|_{\dot H^{1/2}}$ is small. Use one leaf in norm zero or one and all others in norm $1/2$ as in \eref{a6}. This gives a global continuous $H^1$ mild solution with $H^1$ norm tending to zero by dominated convergence.

In this paragraph the function $A(\xi)$ denotes a time-uniform Fourier envelope, distinct from the scalar reciprocal norm $A(h)$ in \eref{b4}. More explicitly, put $r=t-\tau$. The inequality used for the Duhamel integral is
\[
 \eu^{\sqrt t|\xi|-r|\xi|^2}
 \le \eu^{1/2}\eu^{-r|\xi|^2/2}
     \eu^{\sqrt\tau|\eta|}\eu^{\sqrt\tau|\xi-\eta|}.
\]
Time integration of the first two factors times $|\xi|$ costs at most $2\eu^{1/2}/|\xi|$. Assigning a designated leaf norm to a root-to-leaf path in \eref{a2} bounds degree $n$, including the count of all tree shapes, by
\[
 C^n\|f\|_{\dot H^s}\|f\|_{\dot H^{1/2}}^{n-1}
 \qquad(s=0,1/2,1).
\]
Taking the absolute time envelope before the frequency integrations provides a common integrable majorant in each norm. Continuity at the starting time follows by approximation or dominated convergence applied termwise. The additional factor $\eu^{-\sqrt t|\xi|}$ shows that the higher norms also tend to zero, since for $j>0$ the multiplier $|\xi|^j\eu^{-\sqrt t|\xi|}$ is bounded by $C_jt^{-j/2}$.

\subsection{Identification with the given solution}
It coincides with the given weak solution by weak--strong uniqueness. In detail the relative energy inequality for the difference $d$ bounds its convection term by

\begin{equation*}
\|w\|_6\|d\|_3\|\nabla d\|_2
\le \tfrac12\|\nabla d\|_2^2+C\|w\|_6^4\|d\|_2^2 .
\end{equation*}

Here $w$ is the strong restart. The usual cross test is justified first away from the restart by smoothness of $w$ and solenoidal approximation, then by taking the initial endpoint down to the admissible time using strong right continuity there. The displayed bound is integrable on finite intervals by the energy class and bounded $H^1$ norm of $w$. Gronwall gives equality. This is the classical eventual regularity mechanism of Leray \cite{Leray}.

For the cross test, write $v(t)=u(T_0+t)$ and $d=v-w$. On any closed interior time interval, $w$ and $\Dt w$ are smooth with all the required Sobolev bounds. Testing the distributional equation for $v$ against $w$ gives
\begin{align*}
 \frac{d}{dt}\langle v,w\rangle
   =-2\langle\nabla v,\nabla w\rangle
      +\int (v\cdot\nabla)w\cdot v
      -\int(w\cdot\nabla)w\cdot v.
\end{align*}
One way to obtain the required solenoidal test approximants is to cut the Fourier transform of $w$ away from zero and infinity, use the vector potential with symbol $i\xi\times/|\xi|^2$ on that band, and take the curl after a physical compact cutoff. Convergence holds in $H^m$ for any fixed $m$ and likewise for the time derivative, uniformly on the interval by compactness of the paths. A final smoothing gives compact smooth tests. With time cutoffs tending to the indicator of the interval, the boundary terms follow by weak continuity of $v$. The cross integrals are continuous under this approximation by the uniform $L^2$ bound of $v$ and the convergence of $\nabla w$ in $L^\infty$ on the interval.

To pass to time zero, the nonlinear difference in this identity equals $\int(d\cdot\nabla)w\cdot d$ by solenoidality. Its integral is finite near zero by the displayed estimate for $d$. Use \eqref{eq:weak} from the original admissible time, the strong energy equality for $w$, and the initial limit in the cross identity. This gives the stated relative energy estimate, with the remaining dissipation nonnegative after absorption. Thus $v=w$ on each finite interval. The given solution is small in $H^4$ at all sufficiently late times.

\subsection{Restoring the original heat clock}
Take such a $T$ in the inverse chart and put $h=\mathcal V(u(T))$. If $h=0$ the tail vanishes. Otherwise choose $0<d<b<B$ with positive Fourier mass of $h$ in $d\le|\xi|^2\le b$ and define
\begin{equation*}
\widehat g(\xi)=\mathbf1_{|\xi|^2\le B}e^{T|\xi|^2}\widehat h(\xi).
\end{equation*}

In the comparison at time $t$ this removes just the heat tail above $B$ at elapsed time $t-T$. The retained norm at order $p$ is at least $c_h d^{p/2}e^{-b(t-T)}$. For $0\le p\le\log t$ the discarded norm is at most $\|h\|_2 B^{p/2} e^{-B(t-T)}$ for large $t$, by monotonicity above $B$. This proves \eref{b1} and \eref{b2}, decreasing $c$ to allow the fixed time translation.

The inverse heat multiplier in this definition is bounded because the cutoff is fixed. For every $p$ in the required range, the ratio of discarded to retained norm is bounded by
\[
 C_h (B/d)^{p/2}\exp(-(B-b)(t-T)).
\]
This decays faster than every negative power of $t$ uniformly for $0\le p\le\log t$. For the time derivative of a heat term one increases the order by $2k$, and for the energy one uses order $s+k$. These orders both fit. The factor $t-T$ in all small-decay errors can be replaced by $t$ because $T$ is fixed. This completes the proof of \thm{main}.

\section[Spectral thresholds]{Spectral thresholds in initial-data space}\label{sec:threshold}
For $h\ne0$ let $\alpha(h)$ be the essential lower endpoint of $|\xi|^2$ under $|\widehat h(\xi)|^2\,d\xi$. Equation \eref{b1} implies

\begin{equation}\label{eq:a10}
\lim_{t\to\infty}-t^{-1}\log\|U(h,t)\|_2
=\lim_{t\to\infty}\frac{\|\nabla U(h,t)\|_2^2}{\|U(h,t)\|_2^2}
=\alpha(h).
\end{equation}

Indeed exponential tilting by $e^{-2t|\xi|^2}$ puts asymptotically all mass within any fixed distance of the lower endpoint, by comparison with the positive mass in the interval of half that width. The tail of the first moment has the same exponential comparison because $h\in H^1$. The logarithmic limit follows from the same upper and lower bounds. This also proves \eref{a10} for any solution not eventually zero with $h$ taken at the restart. In particular no such flow decays superexponentially.

More precisely, for every $a\ge0$, in the same small $H^1$ chart,

\begin{equation}\label{eq:a11}
\sup_{t\ge0}e^{at}\|U(h,t)\|_2<\infty
\quad\Longleftrightarrow\quad
\widehat h=0\ \text{a.e. on }\{|\xi|^2<a\}.
\end{equation}

This follows from \eref{b1} and the exact heat criterion, including equality at the threshold. The sets on the left in physical initial coordinates are analytic submanifolds, simultaneously straightened by $\mathcal V$ into nested closed linear subspaces intersected with the chart. For $a>0$ they have infinite codimension. No conjugacy of the two evolution laws is claimed.

The spectral subspace in \eref{a11} is closed and complemented in either of the two Hilbert spaces used for the chart. Projection onto it simply multiplies by the indicator of a measurable set invariant under reflection. Both the complement and the subspace are infinite dimensional when $a>0$, since disjoint positive-volume annuli supporting nonzero tangential fields can be chosen on each side. This proves the submanifold assertion in the split Banach manifold sense.

\begin{corollary}\label{cor:nesting}
Let $0\le a<b$. In the chart, data whose solution has threshold at least $b$ form a relatively closed nowhere dense subset of those whose solution has threshold at least $a$. The threshold is the supremum of $c\ge0$ such that $\sup_{t\ge0}\eu^{ct}\|u(t)\|_2<\infty$, with the value $+\infty$ for zero.
\end{corollary}
\begin{proof}
In the profile coordinates, the two conditions say exactly that the low-frequency projections below $b$ and $a$, respectively, vanish. The first is closed and misses arbitrarily small perturbations supported in the intervening annulus, which preserve the second condition.
\end{proof}

\begin{corollary}[Exact rates at the endpoint]\label{cor:end}
If $u$ has a nonzero tail with threshold $\alpha$, then for each $s\ge0$,
\[
  \lim_{t\to\infty} \eu^{\alpha t}\||D|^s u(t)\|_2=0,\qquad
  \lim_{t\to\infty}
  \frac{\||D|^{s+1}u(t)\|_2^2}{\||D|^s u(t)\|_2^2}=\alpha.
\]
These limits also hold with $u$ replaced by any fixed time derivative.
\end{corollary}
\begin{proof}
Use the bounded-support datum of \thm{main}. The spectral measure with squared modulus weight $|\xi|^{2s+4k}$ has the same essential lower endpoint in squared frequency and no atom there. Dominated convergence after removing the bottom exponential gives the first assertion. Exponential concentration near that endpoint gives the second as in \eref{a10}. The relative estimates transfer both conclusions to the solution.
\end{proof}

\begin{remark}
The strict endpoint vanishing does not imply any prescribed further algebraic gain. For example, for a given $b\ge0$, take the density supported on $b<\lambda<b+\eu^{-1}$ given by
\[
 p(b+x)=\frac1{x(\log(1/x))^2}.
\]
It has finite mass and the Laplace transform with $\eu^{-bt}$ removed is at least $\eu^{-1}/\log t$ for $t>\eu$, by integrating only up to $1/t$. The scalar theorem below realizes such an energy with velocity threshold $b/2$.
\end{remark}

\subsection{When the initial heat flow has a different rate}
We give a quantitative example illustrating the need for $\mathcal W$. The formula also relates the spectral gap of the profile to the integrated stress of the physical velocity. Write $P_\theta=I-\theta\otimes\theta$ for $\theta\in S^2$.

\begin{proposition}\label{prop:discrepancy}
Suppose a global regular solution from $f\in H^4_\sigma$ satisfies $\|u(t)\|_2\le C\eu^{-bt}$ for some $b>0$. Put
\[
 D_{ij}=\int_0^\infty\!\int_{\R^3}u_i(t,x)u_j(t,x)\dif x\dif t .
\]
Then $\widehat f$ has a representative near the punctured origin satisfying, uniformly in $\theta$,
\begin{equation}\label{eq:stress}
 \widehat f(r\theta)=i(2\pi)^{-3/2}r P_\theta D\theta+o(r),
       \qquad r\downarrow0 .
\end{equation}
There are arbitrarily small regular examples with $D$ nonscalar and positive exponential threshold. For each of these, the free heat evolution of the initial datum satisfies
\[
 \|H_tf\|_2\sim c_D t^{-5/4}\qquad(c_D>0).
\]
\end{proposition}
\begin{proof}
Take the Fourier form of the ordinary forward mild equation and multiply by $\eu^{t|\xi|^2}$. On every ball $|\xi|^2<b'<b$ the left side tends to zero in $L^2$. On that ball the Duhamel contribution converges uniformly by
\[
 \|\widehat{u_j u_k}(t)\|_\infty
   \le (2\pi)^{-3/2} C^2\eu^{-2bt}.
\]
Hence on the punctured ball the initial transform has representative
\[
 i\,\mathbb P(\xi)
   \left(\int_0^\infty\eu^{t|\xi|^2}
         \widehat{u\otimes u}(t,\xi)\dif t\right)\xi .
\]
The matrix in parentheses is continuous at zero by integrable domination and spatial $L^1$ integrability at each time. This proves \eqref{eq:stress}. Cutting off the region $|\xi|^2\ge b'$ at exponential cost and using $\zeta=\sqrt t\,\xi$ yields
\[
 \lim_{t\to\infty}t^{5/2}\|H_tf\|_2^2
 =(2\pi)^{-3}
 \int_{\R^3}\eu^{-2|\zeta|^2}
          |\mathbb P(\zeta) D\zeta|^2\dif\zeta.
\]
Dominated convergence holds by the linear bound near zero. This limit is strictly positive if $D$ is nonscalar, since a real symmetric matrix preserving every line is scalar.

To construct the examples, choose a nonzero real horizontal solenoidal $h$ with smooth Fourier transform supported on $1<|\xi|<2$. For example take a horizontal rotated gradient of a real Schwartz function with such support. Use $u_\epsilon=U(\epsilon h,t)$ with $\epsilon>0$ small. Every root label lies between the smallest and largest leaf radii, so $a\ge1$. Estimate \eref{b8}, together with \eqref{eq:multi} with the exponential retained, gives
\[
 \|u_\epsilon(t)-\epsilon H_t h\|_2
       \le C_h\epsilon^2\eu^{-t}.
\]
In particular the threshold is at least one, and the integrated stress divided by $\epsilon^2$ tends entrywise to
\[
 D^0=\int_0^\infty\!\!\int H_th\otimes H_th\dif x\dif t .
\]
This matrix has positive trace and zero third diagonal entry. It is nonscalar, so $D$ is nonscalar for all sufficiently small positive $\epsilon$.
\end{proof}
The direction dependence of \eqref{eq:stress} is significant. In the nonscalar examples the homogeneous first-order expression $P_\theta D\theta$ cannot be the restriction of a linear map in $\theta$. Indeed it vanishes on an orthonormal eigenbasis of $D$ but does not vanish identically. Thus these data cannot satisfy $\int (1+|x|)|f(x)|\dif x<\infty$, which would force a differentiable Fourier transform at the origin. This makes explicit the compatibility with asymptotic results obtained under moment hypotheses.

\section[Prescribing the profile]{Prescribing a profile with local data fixed}\label{sec:inverse}

\subsection{Small initial velocities}
Let $g\in L^2_\sigma$ be any nonzero proposed profile. In the notation of \secn{threshold}, define $h_b$ by
\[
 \widehat h_b=\mathbf1_{\{|\xi|^2\le b\}}\widehat g
 \quad\text{for } b>\alpha(g).
\]
Then $h_b\ne0$ for every such $b$. Its $H^4$ norm tends to zero as $b\downarrow\alpha(g)$ by absolute continuity and the zero volume of the bottom sphere. The datum $\mathcal W(h_b)$ is arbitrarily small in $H^4$ for $b$ sufficiently near $\alpha(g)$. By construction it produces $U(h_b,t)$. For positive mass in a smaller annulus $0<d\le|\xi|^2\le b'<b$, the tail estimate of \secn{restart}, with $T=0$, shows that $h_b$ can be replaced throughout by $g$ in the conclusion. In particular this argument does not require that $g$ itself have four derivatives.

\subsection{Effect of shrinking the output ball}
For the stronger assertion fix a global regular $H^4$ datum $f_*$, a ball $B_*$ containing the region to preserve, and a target $g$ with $\alpha(g)=0$. Choose $T$ so large that $\Phi(f)=S_Tf$ takes an open ball about $f_*$ into a small $H^4$ inverse chart. This is possible by \secn{restart} and local continuous dependence through $T$. The neighborhood may be made small enough that all $\Phi(f)$ lie in a convex ball on which the inverse chart has uniformly bounded derivative. We may also assume that the solution paths through $T$ depend Lipschitz continuously on $f$ on this neighborhood.

Write $P_a$ for the projection to $|\xi|^2<a$, $0<a<1$.
\begin{lemma}\label{lem:low}
On a sufficiently small ball as above one has
\begin{equation}\label{eq:lip}
 \operatorname{Lip}_{H^4}(P_a\mathcal V\Phi-P_a)=O_{T,f_*}(a^{1/4}).
\end{equation}
\end{lemma}
\begin{proof}
Use \eref{b8} with the root label there bounded by the maximum leaf frequency. Put the largest leaf in $L^2$ and put one other leaf restricted to $|\eta|<\epsilon$ in Fourier $L^1$ with its denominator, gaining $C\sqrt\epsilon$ in operator norm from $H^4$. On the complementary region place that other leaf in Fourier $L^2$ at cost $\epsilon^{-1}$, obtaining a pointwise bound and gaining $O(a^{3/4})$ on the output ball. The remaining leaves use \eref{b4}. This proves the vanishing Lipschitz estimate for $P_a(\mathcal W-I)$ by multilinearity and summation, and hence for $P_a(\mathcal V-I)$ by composition. For $P_a(\Phi-I)$ the free term costs $Ta$ and the finite-time nonlinear term costs $O_T(a^{5/4})$ by the bounded Fourier convolution of two $L^2$ factors and the multiplier $C|\xi|$. Smooth dependence through $T$ supplies the same bounds on differences.

Indeed, take $\epsilon=\sqrt a$ in the estimate for $\mathcal W-I$. This gives the two factors $\epsilon^{1/2}=a^{1/4}$ and $\epsilon^{-1}a^{3/4}=a^{1/4}$. We spell out the uniformity in the inputs. For any one tree of degree $n\ge2$ apply \eref{b8} at zero time and partition by largest leaf $i$. Choose $j\ne i$ and apply the two bounds above to that leaf. In the low case the $L^2$ convolution norm is controlled by the largest leaf and all other leaves are in $L^1$. In the high case both $i$ and $j$ are in $L^2$ and the convolution is estimated in $L^\infty$. On the output ball the $H^4$ weight is bounded by $4$. The total bound is
\[
 C^n n\,a^{1/4}\prod_{i=1}^n\|h_i\|_{H^4}.
\]
For a difference of two diagonal inputs replace one factor by the difference and sum over $n$ positions. Summability on a fixed small ball follows. For the inverse use $\mathcal V-I=-(\mathcal W-I)\circ\mathcal V$. For the time-$T$ map use \eqref{eq:mild} and the boundedness of $\widehat{v\otimes w}$ by $C\|v\|_2\|w\|_2$. The norm of the output multiplier on the low ball is bounded by $C(\int_0^{\sqrt a}r^4\dif r)^{1/2}=Ca^{5/4}$. This proves \eqref{eq:lip}.
\end{proof}

\subsection{An exterior correction}
Take a real smooth compactly supported $\chi$ equal to one on a neighborhood of $B_*$. For low fields $q=P_a q$ set
\begin{equation*}
Eq=\operatorname{curl}\left[\chi(x)\left(\int_0^1 r q(rx)\,dr\right)\times x\right].
\end{equation*}

Before multiplication by $\chi$, the identity
\[
 \operatorname{curl}\left[\left(\int_0^1r q(rx)\dif r\right)\times x\right]
 =\int_0^1\partial_r\big(r^2 q(rx)\big)\dif r=q(x)
\]
uses $\operatorname{div}q=0$. Hence $(I-E)q$ is solenoidal and zero on the prescribed region. For every multi-index of order at most five, Fourier Cauchy--Schwarz on $|\xi|<\sqrt a$ gives $\|\partial^\beta q\|_\infty\le C a^{3/4}\|q\|_{H^4}$. Since the physical cutoff has fixed compact support,
\[
 \|Eq\|_{H^4}\le C_\chi a^{3/4}\|q\|_{H^4}.
\]
We solve the equation on the closed Hilbert subspace $P_a H^4_\sigma$
\begin{equation*}
P_a\mathcal V\Phi(f_*+(I-E)q)=P_a H_T g .
\end{equation*}

The operator $P_a H_T$ has $L^2$ to $H^4$ norm at most $4$. Here the desired profile $g$ is specified in the original clock. Its profile at the restart must be $H_Tg$ on this band, since $\exp(-(t-T)|\xi|^2)\exp(-T|\xi|^2)=\exp(-t|\xi|^2)$. Subtract the difference of the two sides from $q$. On a fixed small ball the resulting map has Lipschitz constant tending to zero by \eqref{eq:lip} and the bound on $E$. Its value at zero has norm $r_a\to0$ because both fixed inputs have $L^2$ mass tending to zero on the shrinking ball. Once the Lipschitz constant is below $1/2$, the ball of radius $2r_a$ is mapped into itself. If $r_a=0$, zero already solves the problem. Otherwise the contraction theorem gives a solution in this ball.

Set $f=f_*+(I-E)q$. The constructed solution is regular through $T$ and continues globally in the small chart thereafter. Its effective field $h=\mathcal V\Phi(f)$ satisfies
\[
 P_aH_{t-T}h=P_aH_tg\qquad(t\ge T).
\]
Because $\alpha(g)=0$, there is positive target mass in an annulus $0<d\le|\xi|^2\le b<a$. The part above $a$ in each heat comparison is exponentially negligible in the required order range. The proof of \thm{inverse} is complete.

\subsection{Preserving finitely many constraints}
\begin{proposition}\label{prop:constraints}
Suppose in addition that $F$ is a $C^1$ map from a neighborhood of $f_*$ in $H^4_\sigma$ into $\R^m$ and that $DF(f_*)$ maps the closed subspace of fields vanishing on $B_*$ onto $\R^m$. The datum in the local prescription can be chosen to satisfy $F(f)=F(f_*)$.
\end{proposition}
\begin{proof}
Choose a linear right inverse $D$ taking values in the indicated subspace. Make the perturbation $(I-E)q+Dz$, with $z\in\R^m$. Append the residual $F(f)-F(f_*)$ to the equation on the low subspace. At $(q,z)=(0,0)$ the diagonal derivative blocks of this combined residual are $I+o(1)$ and $I$. The upper right block tends to zero by \eqref{eq:lip} and $\|P_a D\|\to0$ since the range of $D$ is finite dimensional. The lower left block tends to zero by the bound on $E$ and $\|DF(f_*)P_a\|\to0$, using the Riesz representatives of the finitely many functionals. On a sufficiently small fixed ball the derivative differs from the identity by less than $1/2$ for all small $a$, by continuity of $DF$ and the uniform bounds for the low projection. The residual at zero again tends to zero. The same contraction in the product space proves the result.
\end{proof}

\section[Energy laws]{An exact classification of the scalar laws}\label{sec:scalar}
\subsection{The radial measure}
Let $u$ have a nonzero tail, and $g$ be as in \thm{main}. With $\mu$ the image of $|\widehat g|^2\dif\xi$ under $\xi\mapsto2|\xi|^2$, the profile gives \eref{b3} directly. The measure is absolutely continuous by polar integration. Indeed, at $\lambda=2r^2>0$ its density is
\[
 f(\lambda)=\frac r4\int_{S^2}|\widehat g(r\theta)|^2\dif\theta.
\]
It has bounded support and total integral $\|g\|_2^2$. Conversely for every such nonzero nonnegative density, choose an even real tangential vector field $b_0$ of unit $L^2$ norm on the unit sphere. For example take the normalized tangential projection of a nonzero constant vector. Set
\begin{equation}\label{eq:radial}
 \widehat g(r\theta)=\left(4 f(2r^2)/r\right)^{1/2} b_0(\theta).
\end{equation}
The density calculation proves square integrability, and tangentiality and symmetry give a real solenoidal field. By \thm{inverse} we then have all the desired estimates for that density simultaneously.

\subsection{The obstruction at the bottom of the spectrum}
For the rest of this section use the Bernstein representation of a nonzero completely monotone function \cite[Theorem 1.4]{SSV},
\[
 F(t)=\int_{[0,\infty)}\eu^{-t\lambda}\dif\mu(\lambda),
 \qquad F(t)<\infty\quad(t>0).
\]
The bottom $b=\inf\operatorname{supp}\mu$ satisfies
\begin{equation}\label{eq:bottom}
 \lim_{t\to\infty}-t^{-1}\log F(t)=b,\qquad
 \lim_{t\to\infty}\eu^{bt}F(t)=\mu(\{b\}).
\end{equation}
For the first limit use $F(t)\le \eu^{-b(t-1)}F(1)$ for $t\ge1$ and, for any $\epsilon>0$, the lower bound from the positive mass of $[b,b+\epsilon]$. For the second use dominated convergence against the finite tilted measure $\eu^{-\lambda}\dif\mu$. Thus being asymptotic to a pure exponential with positive coefficient is equivalent to a bottom atom. For a heat field the measure has no such atom. If $F$ is equivalent to its energy, the two limits in \eqref{eq:bottom} agree with the corresponding heat limits, excluding the atom for $F$ as well. This proves necessity in \thm{scalar}, even with only relative $o(1)$ assumed for energy.

\subsection{A simultaneous density approximation}
For a measure $\nu$ write $L_p(t,\nu)=\int\lambda^p\eu^{-t\lambda}\dif\nu(\lambda)$. All these moments are finite at positive times for measures in the Bernstein representation.
\begin{lemma}\label{lem:spread}
Suppose $\mu$ is as above and $\mu(\{b\})=0$. Given $B>b$ there is a nonnegative integrable density $f$ on $[b,B+1]$ of spectral bottom $b$ such that for every $A>0$,
\[
 \sup_{0\le p\le\log t}
 \left|\frac{L_p(t,f\dif\lambda)}{L_p(t,\mu)}-1\right|
     =O_{A,\mu,B}(t^{-A}).
\]
\end{lemma}
\begin{proof}
First discard $\lambda>B$. For $0<d_0\le b_0<B$ with $\mu([d_0,b_0])>0$, the denominator is at least $d_0^p\eu^{-b_0t}\mu([d_0,b_0])$. The discarded part is bounded by $B^p\eu^{-B(t-1)}F(1)$ when $p\le\log t$ and $t$ is large. This follows by monotonicity of $x^p\eu^{-(t-1)x}$ on $x\ge B$. The ratio is exponentially small. We can choose the required interval since there is no atom at $b$.

For $b<\lambda\le B$, choose measurably a dyadic $d\in(0,1]$ with $m=\mu([d,(b+\lambda)/2])>0$ by taking the first such $d=2^{-j}$, $j\ge0$. Spread the unit point at $\lambda$ uniformly to the right over length

\begin{equation*}
\delta=\min\{1,\lambda m \exp(-1/(\lambda-b)^2-(\log d)^2)\}.
\end{equation*}

Integrating these probabilities against the truncated measure gives a density by Tonelli. The kernel changes by at most $(B+1)^p (t+p/\lambda)\delta e^{-t\lambda}$ per point. The full moment is at least $m d^p e^{-t(b+\lambda)/2}$. The relative cost per point is therefore at most

\begin{equation*}
C_B(t+p)(B+1)^p
\exp\big(p^2/4-1/(\lambda-b)^2-t(\lambda-b)/2\big),
\end{equation*}

uniformly in the point being spread. More precisely, to bound the original kernel variation use the derivative in the spectral variable on the interval $[\lambda,\lambda+\delta]$. Its absolute value is bounded by $(B+1)^p(t+p/\lambda)\eu^{-t\lambda}$. The denominator estimate uses only mass in $[d,(b+\lambda)/2]$. The negative log term absorbs $d^{-p}$ since
\[
 -(\log d)^2-p\log d\le p^2/4.
\]
Also, writing $x=\lambda-b>0$, one has
$x^{-2}+tx/2\ge c t^{2/3}$ by dilation. This dominates every term of order $(\log t)^2$ in the exponent. Thus the uniform estimate decreases faster than every inverse power. Integration over the finite truncated measure preserves it. Tonelli's theorem applies to the nonnegative interval densities. The choice of the first dyadic $d$ is measurable because each test involves the distribution function of a fixed measure. Each interval starts at its generating point and has positive length. A positive mass of generating points below $b+\epsilon/2$ therefore gives positive new mass below $b+\epsilon$, proving the spectral-bottom assertion.
\end{proof}

Apply \eqref{eq:radial} to this density and use the profile prescription. In \eref{b3} the order $p=s+k$ lies within the range of Lemma~\ref{lem:spread}, both for any fixed orders eventually and throughout \eref{b2} for all sufficiently large times. The relative errors compose multiplicatively. This proves \thm{scalar}. If $b=0$ the local prescription and Proposition~\ref{prop:constraints} are available as well.

\subsection{Examples with different scales}
\begin{example}[Algebraic decay]
Let $\beta>0$ and take $F(t)=(1+t)^{-\beta}$. Its representing measure has density $\lambda^{\beta-1}\eu^{-\lambda}/\Gamma(\beta)$. The simultaneous estimates read, for fixed $s,k$,
\[
 (-1)^k\frac{d^k}{dt^k}\||D|^s u(t)\|_2^2
 =
 \frac{\Gamma(\beta+s+k)}{2^s\Gamma(\beta)}
 (1+t)^{-\beta-s-k}\big(1+o(t^{-1/4})\big).
\]
Every $\beta$ is allowed. This construction does not prescribe an integrable initial velocity or any spatial moment.
\end{example}

\begin{example}[A stretched exponential]
For $a>0$ the function $F(t)=\eu^{-a\sqrt t}$ is completely monotone. Indeed $-\partial_t$ maps $t^{-q}F(t)$ for $q\ge0$ to a nonnegative linear combination of two terms of the same form with exponents $q+1$ and $q+1/2$. Its spectral bottom is zero by \eqref{eq:bottom}, with no atom there. We get a flow with
\[
 E(t)\sim \eu^{-a\sqrt t},\qquad
 \|\nabla u(t)\|_2^2\sim\frac{a}{4\sqrt t}\eu^{-a\sqrt t}.
\]
In particular, the ratio of the energy at half time to the energy at time $t$ can grow faster than every polynomial even with spectral bottom zero. One can keep an arbitrary bounded region of an existing global regular initial state fixed.
\end{example}

\begin{example}[Discrete rates without a least rate]
Let $b\ge0$, $b_j\downarrow b$ strictly, $c_j>0$ and $\sum c_j<\infty$. Then $F(t)=\sum c_j\eu^{-b_jt}$ is allowed. The construction replaces an infinite set of atoms by a density while retaining all the normalized moments to the stated precision. Adding a positive multiple of $\eu^{-bt}$ makes the modified function impossible, even for a bare energy equivalent.
\end{example}

\section[Regular variation]{Power laws and two-time correlations}\label{sec:power}

\subsection{A characterization through instantaneous dissipation}
For comparison with \thm{windows}, consider solutions whose normalized energy has a limit along \emph{every} large scale. A positive function $E$ on a tail is regularly varying of index $-\beta$ if $E(t\tau)/E(t)\to \tau^{-\beta}$ for each $\tau>0$. See \cite{BGT} for the general theory. We give the arguments needed here to track fractional orders explicitly.

\begin{theorem}[Equivalent limits]\label{thm:power}
On a nonzero Leray--Hopf tail and for $\beta\ge0$ the following conditions are equivalent.
\begin{enumerate}
 \item $E$ is regularly varying of index $-\beta$.
 \item $2t\|\nabla u(t)\|_2^2/E(t)\longrightarrow\beta$.
 \item The probability laws of $2t|\xi|^2$ under
      $|\widehat u(t,\xi)|^2\dif\xi/E(t)$ converge weakly to the gamma law with shape $\beta$ and rate one, interpreted as the unit atom at zero when $\beta=0$.
\end{enumerate}
Under these conditions, for $\beta>0$, $s\ge0$ and integer $k\ge0$,
\begin{equation}\label{eq:gamma}
 \frac{(-1)^k t^{s+k}}{E(t)}
        \frac{\mathrm d^k}{\mathrm dt^k}\||D|^s u(t)\|_2^2
 \ \longrightarrow\ 2^{-s}\frac{\Gamma(\beta+s+k)}{\Gamma(\beta)}.
\end{equation}
For $\beta=0$ the limit is $1$ for $s=k=0$ and zero in all other cases. The energy ratios in the first assertion converge smoothly on compact positive $\tau$-intervals.
\end{theorem}

\begin{proof}
Let $g$ be a profile of \thm{main}, $F(t)=\|H_tg\|_2^2$, and let $\nu_t$ denote the law of $2t|\xi|^2$ for the probability density $|\widehat{H_tg}|^2/F(t)$. The laws in part 3 differ from $\nu_t$ by $o(t^{-1/4})$ in total variation. Indeed for nonzero $v,w$ in $L^2$,
\begin{align*}
 \left\|\frac{|\widehat v|^2}{\|v\|_2^2}
       -\frac{|\widehat w|^2}{\|w\|_2^2}\right\|_{1}
 &\le 2\left\|\frac{v}{\|v\|_2}-\frac{w}{\|w\|_2}\right\|_2
 \le 4\frac{\|v-w\|_2}{\|w\|_2}.
\end{align*}
Taking the image under any measurable map preserves this upper bound, uniformly in the map. This argument also applies to observables retaining the direction of each frequency.

Suppose part 1 holds. It then holds for $F$ since $F(t)/E(t)\to1$. For every $z>-1$,
\begin{equation}\label{eq:nu}
 \int\eu^{-z x}\dif\nu_t(x)=\frac{F((1+z)t)}{F(t)}
       \longrightarrow(1+z)^{-\beta}.
\end{equation}
In particular the exponential moment of order $1/2$ stays bounded, giving tightness. Every weak limit has Laplace transform $(1+z)^{-\beta}$ for $z\ge0$. The transform determines the measure, for instance by taking integer $z$ and using polynomial density under $x\mapsto\eu^{-x}$. Direct integration gives the stated gamma law, of density $x^{\beta-1}\eu^{-x}/\Gamma(\beta)$ when $\beta>0$. This proves part 3. The exponential moment also gives convergence of moments $\int x^p\dif\nu_t$ at every fixed $p\ge0$. To recover \eqref{eq:gamma} use
\[
 \frac{t^{s+k}}{F(t)}2^k M_{s+k}(t;g)^2
   =2^{-s}\int x^{s+k}\dif\nu_t(x)
\]
and \thm{main}. This use of the full hierarchy is important. A total variation estimate alone would not control the moments of the nonlinear field.

Part 3, in turn, gives \eqref{eq:nu} first for $z\ge0$ by bounded continuous testing. Thus $F(\tau t)/F(t)\to\tau^{-\beta}$ for $\tau\ge1$. For $0<\tau<1$ take the reciprocal of the comparison at base time $\tau t$ with dilation $1/\tau$. The limit is positive so this gives part 1 for $F$, hence also for $E$. By \eqref{eq:gamma} at $s=1,k=0$, part 1 implies part 2. Conversely if part 2 holds, the energy identity gives
\[
 \log\frac{E(\tau t)}{E(t)}
  =-\int_1^\tau\frac{2rt\|\nabla u(rt)\|_2^2}{E(rt)}\,\frac{\mathrm dr}r
   \longrightarrow -\beta\log\tau .
\]
The convergence is uniform on compact positive intervals, as the integrand's scaled factor has an ordinary limit. Apply \eqref{eq:gamma} at $s=0$ and base time $\tau t$ and multiply by $E(\tau t)/E(t)$ and $\tau^{-k}$. The same observation gives uniform convergence of every derivative and proves the final assertion.
\end{proof}

\subsection{The autocorrelation on logarithmic time}
The comparison also gives a vector statement that is not encoded merely in the marginal distribution of the energy.
\begin{corollary}\label{cor:autocorrelation}
Under the hypotheses and equivalent conditions of \thm{power}, for any $a,b>0$,
\[
 \frac{\langle u(at),u(bt)\rangle}
      {\|u(at)\|_2\|u(bt)\|_2}
   \longrightarrow\left(\frac{2\sqrt{ab}}{a+b}\right)^\beta.
\]
For $\beta>0$ replacing both velocities by their corresponding $|D|^s\partial_t^k$ derivatives in this ratio replaces $\beta$ by $\beta+s+2k$. Both limits hold uniformly on compact sets of the positive pair $(a,b)$.
\end{corollary}
\begin{proof}
Replacing each normalized vector by the normalized comparison vector costs $o(t^{-1/4})$ uniformly on such compact sets. The heat scalar product is exactly $F((a+b)t/2)$ for velocity, by the semigroup property and self-adjointness. The denominator for the heat vectors is $\sqrt{F(at)F(bt)}$. Apply the first condition of \thm{power} and its local uniformity. For the differentiated version use the same identity with $F$ replaced by $M_{s+2k}(\cdot;g)^2$. For $\beta>0$, \eqref{eq:gamma} and \thm{main} show that this function is asymptotic to a positive constant times $t^{-s-2k}E(t)$. The latter has the required regular variation with the specified index.
\end{proof}
Putting $a=\eu^x$ and $b=\eu^y$ gives the translation-invariant kernel $\cosh((x-y)/2)^{-\beta}$. For $\beta=0$ this says that the two normalized velocities approach one another in $L^2$ at any fixed multiplicative separation of their times. The case $\beta>0$ instead gives a strict loss of correlation at every such separation other than one.

\subsection{Exponential rates and absence of a compactness assumption}
The power-law characterization excludes positive spectral thresholds. For example $F(t)=\eu^{-bt}(1+t)^{-\gamma}$ with $b,\gamma>0$ is allowed by \thm{scalar}. Its normalized energy ratios diverge for $\tau<1$ and vanish for $\tau>1$. A rescaled derivative comparison after removing $\eu^{-bt}$ would be more sensitive: it takes linear combinations with significant cancellation. We have proved relative control for the derivatives themselves, and make no general inference here about relative errors of arbitrary cancelling combinations. The matrix obstruction of \secn{negative} gives a concrete reason for this distinction.

\section[Normalized limits]{Limits under normalization by the measured energy}\label{sec:windows}
We now consider a different question from \thm{scalar}. Observe the flow at multiples of a large time $T$, normalizing by its \emph{actual} size at $T$. Only an unbounded set of observation times is needed for a generic realization of every admissible limit. This addresses very sparse sampling and also permits the initial velocity to be held fixed on a ball. For universality phenomena under dilation for the linear heat equation, see \cite{CDW}.

\subsection{Velocity and energy on a common time interval}
Let $\mathcal G$ be the open subset of $H^4_\sigma$ consisting of global regular data. To verify openness, take a sufficiently late time $T_0$ at which a given regular solution lies in the small inverse chart. Regularity through $T_0$ and inclusion in this chart persist in a neighborhood by \secn{weak}. The chart supplies global regular continuation for these neighbors.

For a solution from $\mathcal G$, define
\begin{equation}\label{eq:windows}
 V_T(\tau,y)=\frac{T^{3/4}u(T\tau,\sqrt T y)}{\|u(T)\|_2},
 \qquad
 F_T(\tau)=\frac{E(T\tau)}{E(T)}
 \qquad(\tau>0)
\end{equation}
when the denominator is nonzero. Thus $\|V_T(1)\|_2=1$ and $F_T(\tau)=\|V_T(\tau)\|_2^2$. The spatial norms will always be on all of $\R^3$. For velocity use convergence in
\[
 \mathcal X=\bigcap_{j,m\ge0} C^j_{\rm loc}((0,\infty);H^m_\sigma).
\]
Here $j,m$ are integers. For energy use $C^\infty_{\rm loc}((0,\infty))$. Let $\mathcal T$ consist of all $V\in\mathcal X$ satisfying $\partial_\tau V=\Delta V$ and $\|V(1)\|_2=1$. The heat solutions in $\mathcal T$ need not have a finite-energy extension to time zero.

Fix a closed ball $B_*$ and a real $f_*\in\mathcal G$. Consider the slice
\[
  \mathcal G_*=\{f\in\mathcal G:f=f_*\ \text{a.e. on }B_*\}
\]
in its relative topology. It is open in a closed affine subspace of $H^4_\sigma$, and hence is a Baire space. The case without a local constraint is included by omitting the restriction.

\begin{theorem}[All normalized limits]\label{thm:windows}
For every unbounded set $\Lambda\subset[1,\infty)$ there is a residual subset of $\mathcal G_*$ such that each of its elements gives a solution whose limits along subsequences $T\in\Lambda$, $T\to\infty$, are precisely
\begin{enumerate}
\item all of $\mathcal T$ for $V_T$,
\item all completely monotone $F$ with $F(1)=1$ for $F_T$.
\end{enumerate}
The sequences may depend on the target. The two upper inclusions hold for every datum in $\mathcal G$.
\end{theorem}
In the second part even $F\equiv1$ or $F(\tau)=\exp(-a(\tau-1))$, $a>0$, can occur. By \thm{scalar} neither is an equivalent on the entire tail. For those targets the velocity and energy statements cannot in general use the same sequence. Strong convergence of the velocity would give an absolutely continuous spectral measure for the energy on any later interval.

\subsection{Necessity}
The rescaled equation is
\[
 \partial_\tau V_T-\Delta V_T
   = T^{-1/4}\|u(T)\|_2\,\mathcal D(V_T\otimes V_T).
\]
Its coefficient tends to zero by the energy bound. Thus any strong limit on compact positive time intervals satisfies the heat equation, and the normalization is preserved. For a nonzero tail the signs of any fixed number of energy derivatives alternate eventually by \thm{main}. For every $j$,
\[
 (-1)^jF_T^{(j)}(\tau)=
 \frac{T^j}{E(T)}(-1)^jE^{(j)}(T\tau)
\]
is therefore nonnegative on a fixed compact positive interval for all sufficiently large $T$. This passes to every smooth limit. An eventually zero tail gives no sequence with nonzero denominators.

\subsection{A countable dense set of heat targets}
For a heat solution $V\in\mathcal T$, the heat identity
$V(t)=H_{t-s}V(s)$ for $0<s<t$ follows from uniqueness in $L^2$ by the energy identity. Consequently $a(\xi)=\exp(s|\xi|^2)\widehat V(s,\xi)$ is locally square integrable, with the same local equivalence class for all $s>0$. At any $t>0$,
\[
 \widehat V(t,\xi)=\eu^{-t|\xi|^2}a(\xi)
\]
and every polynomially weighted right side is square integrable. Truncate $a$ to $j^{-1}\le|\xi|\le j$ and use it as a Fourier heat datum. These trajectories converge to $V$ in $\mathcal X$. Indeed on $[\alpha,\beta]\subset(0,\infty)$, after each fixed number of space and time derivatives, the discarded part is bounded in $L^2$ by a constant times the discarded $L^2$ norm at time $\alpha/2$. The normalization at time one can be restored by scalar multiplication tending to one.

On each closed annulus the real solenoidal $L^2$ fields form a separable space, and the map to a heat trajectory is continuous into $\mathcal X$. Choosing countable dense subsets on the annuli and normalizing at one therefore gives countably many targets of the form $H_\tau\psi$, with bounded Fourier support away from zero, dense in $\mathcal T$.

\subsection{Realization on a prescribed neighborhood}
Fix one such target, a datum $f\in\mathcal G_*$ and a neighborhood $\mathcal O$ of $f$ in this slice. Choose a restart time $T_0$ and the local construction of \secn{inverse} centred at $f$. We emphasize the order of the choices. First choose a fixed $a>0$ small enough that the contraction has constant below $1/2$ and the correction for target zero lies well within the permitted neighborhood. By the same argument every target $z\in P_a H^4_\sigma$ of sufficiently small norm occurs as
\[
 P_a\mathcal V S_{T_0} f_z=z,\qquad f_z\in\mathcal O .
\]
Indeed the norm of the correction is at most twice the residual at zero, bounded by $2(\|P_a\mathcal V S_{T_0}f\|_{H^4}+\|z\|_{H^4})$. All full profiles $h_z=\mathcal V S_{T_0} f_z$ lie in a common small ball. This step uses only a local statement about initial data. In particular the target need not reach frequency zero.

Choose an amplitude $\kappa>0$ sufficiently small and for large $T$ prescribe the field
\begin{equation}\label{eq:target}
 \widehat z_T(\xi)=\kappa T^{3/4}\eu^{-T_0|\xi|^2}
                    \widehat\psi(\sqrt T\,\xi).
\end{equation}
For all sufficiently large $T$ it lies in the chosen low space. Its norm there is at most $\kappa(1+a)^2\|\psi\|_2$. Write $h_T=h_{z_T}$ and $u_T$ for the solution from $f_{z_T}$. In the original clock the low heat term satisfies exactly
\[
 T^{3/4}(H_{T\tau-T_0}z_T)(\sqrt T\,\cdot)
        =\kappa H_\tau\psi
\]
for $T\tau>T_0$. The other frequencies of $h_T$ have squared radius at least $a$. On $[\alpha,\beta]$ and at fixed order $p$ their rescaled heat contribution in $\dot H^p$ is bounded by
\[
 C_{p,\alpha}\exp(-a T\alpha/4)\sup_T\|h_T\|_2
\]
for large $T$. Here we used $T\tau-T_0\ge T\alpha/2$ and absorbed $T^{p/2}|\xi|^p$ into half the exponential.

The nonlinear approximation must be uniform as $h_T$ varies. For spatial order $s$ and time order $k$ fixed, the explicit bounds \eref{b12} and \eref{b13} give, at elapsed time $t'$ large,
\[
 \||D|^s \partial_{t'}^k(U(h_T,t')-H_{t'}h_T)\|_2
 \le C_{s,k}(t')^{-1/4} M_{s+2k}(t';h_T).
\]
In fact $A(U(h_T,t'))=O((t')^{-1/4})$ uniformly by \eref{b4} and \eref{b12} at orders zero and one. We have used the big-oh bound, since the little-oh limit established earlier is pointwise in the datum. Multiplying by $T^{(s+2k)/2}$ and taking $t'=T\tau-T_0$ shows convergence of the rescaled velocity, before dividing by its norm, to $\kappa H_\tau\psi$ in $\mathcal X$. The normalizing factor $\|u_T(T)\|_2$ tends to $\kappa>0$. Thus for each sufficiently large $T$, and in particular for arbitrarily large $T\in\Lambda$, the target can be approximated as accurately as desired by a member of $\mathcal O$.

\subsection{Passage to one datum}
For fixed $T$ the condition that the denominator be positive and that $V_T$ approximate a specified target in finitely many of the defining seminorms to a specified positive tolerance is open in $\mathcal G_*$. This follows from finite-time continuous dependence through the last time used and smoothing on the compact interior intervals. To verify the latter dependence directly, the proof of \secn{weak} applies to differences by bilinearity. On a shortened interval it successively bounds higher Sobolev norms of the difference by a constant times the original $H^4$ difference. The time derivatives then follow from the equation.

For each integer $m\ge2$ use the window $[1/m,m]$, test time orders and space orders at most $m$, and take tolerance $1/m$. For each countable target take the union of the above open conditions over $T\in\Lambda$, $T\ge m$. Each union is dense by the preceding construction. The countable intersection is residual. For a datum in it, a diagonal choice using density of the targets gives every $V\in\mathcal T$ as a subsequential limit. The construction guarantees positive denominators at arbitrarily late times.

\subsection{Closure of the energy histories}
Convergence of velocities in $\mathcal X$ implies smooth local convergence of squared norms. It remains to prove that energy histories of normalized heat fields are dense in the asserted cone section. Write
\[
 F(\tau)=\int_{[0,\infty)}\eu^{-\tau\lambda}\dif\mu(\lambda),
 \qquad F(1)=1 .
\]
On $[1/m,m]$ truncate the integral to a compact spectral interval with error smaller than $1/m$ in the derivatives of orders at most $m$. This is possible because $\int \eu^{-\lambda/(2m)}\dif\mu$ is finite. On that compact interval each of the kernels $\lambda^j\eu^{-\tau\lambda}$ is uniformly continuous jointly in $\tau,\lambda$. Replacing each subinterval by a point carrying its mass thus approximates the integral by a finite positive exponential sum. Spreading each of the finitely many atoms into a sufficiently short positive interval, even for an atom at zero, gives the same approximation by compactly supported densities away from zero. Normalize the resulting transforms at time one. The convergence is preserved because on each fixed time window the approximants and each fixed derivative are bounded and the normalization tends to one.

Formula \eqref{eq:radial} realizes these densities exactly as heat energy histories. Thus on the same residual set a second diagonal choice gives all the scalar limits. This proves \thm{windows}.

\begin{corollary}[Oscillation of the scaled Dirichlet quotient]
For the same residual set, the set of finite limit points of
\[
 T\,\frac{\|\nabla u(T)\|_2^2}{\|u(T)\|_2^2},\quad T\in\Lambda,\quad T\to\infty,
\]
is $[0,\infty)$. Its upper limit is infinite.
\end{corollary}
\begin{proof}
This quantity is $-F_T'(1)/2$. For each $c\ge0$ use the limit $F(\tau)=\exp(-2c(\tau-1))$. These yield every finite nonnegative number, and nothing negative is possible. An unbounded sequence of such limit values gives the last assertion.
\end{proof}
In particular strict eventual decrease of the unscaled quotient, proved in \secn{curvature}, is compatible with arbitrarily large relative oscillations after multiplication by elapsed time.

\section[Sharpness]{Sharpness against arbitrary free trajectories}\label{sec:sharp}

\subsection{A profile with isolated spatial scales}
We construct a \emph{single} solution for which no heat trajectory can have relative velocity error $O(t^{-1/4-\varepsilon})$ for any $\varepsilon>0$.

Choose a real solenoidal Schwartz field $v$ with smooth Fourier support in $1<|\xi|<2$ such that $\mathcal D(v\otimes v)\ne0$. For an explicit choice, take a real Schwartz $\psi$ with nonzero smooth Fourier transform supported in this annulus and set $v=(\partial_2\psi,-\partial_1\psi,0)$. The matrix $A=\int v\otimes v$ is nonzero with third diagonal entry zero, hence nonscalar. At small frequencies in any direction $\theta$ with $A\theta$ not parallel to $\theta$, the projected divergence has nonzero leading term proportional to $|\xi|\mathbb P(\theta)A\theta$.

Set $R_j=e^{j^2}$ and $b_j=c e^{-j^{3/2}}$ with $c>0$ sufficiently small. Let

\begin{equation*}
h(x)=\sum_{j\ge1}b_j R_j^{-3/2}v(x/R_j),\qquad u(t)=U(h,t).
\end{equation*}

The series converges in $H^4$ and the datum $\mathcal W(h)$ may be taken arbitrarily small. On each compact interval of positive times,

\begin{equation}\label{eq:a15}
w_j(t,x)=b_j^{-1} R_j^{3/2}u(R_j^2t,R_jx)
\longrightarrow H_t v
\quad\text{in }C_tL^2_x .
\end{equation}

Indeed for the heat profile the $j$th term gives precisely $H_tv$. The earlier terms cost at most $C b_j^{-1}e^{-l(R_j/R_{j-1})^2}\sum_{i<j}b_i$ on $t\ge l>0$. The later terms cost at most $C b_j^{-1}(\sum_{i>j}b_i^2)^{1/2}$ by disjoint Fourier supports. Since $b_{j+1}/b_j\to0$, the ratio tends to zero, the earlier bound vanishes, and $R_j^{-\delta}/b_j\to0$ for every $\delta>0$. Equation \eref{b1} gives \eref{a15}.

The rescaled functions obey
\[
 \partial_t w_j-\Delta w_j=\epsilon_j\mathcal D(w_j\otimes w_j),
 \qquad \epsilon_j=b_jR_j^{-1/2}.
\]
Fix a compact time interval $I$ contained in $(0,\infty)$ with nonempty interior. For the moment keep $R_j=\eu^{j^2}$. The rescaled versions of the heat fields $H_t h$ converge to $H_t v$ on $I$ in every fixed homogeneous Sobolev norm $\dot H^p$, $p\ge0$. Indeed a packet from index $i$ has rescaled Fourier radius in $(R_j/R_i,2R_j/R_i)$, so the extra weight is at most $2^p$ for $i>j$ and the factor $(2R_j/R_i)^p$ for $i<j$ can be absorbed in half the earlier exponential. By \eref{b1} in the small data chart we obtain
\begin{equation}\label{eq:scaleall}
 \||D|^s\partial_t^k(w_j-H_t v)\|_{C(I;L^2)}
     \longrightarrow0
 \qquad (s\ge0,\ k\in\mathbb N_0).
\end{equation}
Indeed the spatial and time factors from the change of variables combine to $R_j^{s+2k}/b_j$, exactly the rescaling of the comparison norm. Here and in this section \eref{b1} uses $g=h$.

\subsection{A test separated from frequency zero}
Put $Q(t)=\mathcal D(H_tv\otimes H_tv)$. We need the following nonvanishing observation.
\begin{lemma}
For each integer $k\ge0$, $\partial_t^k Q$ is nonzero on some compact interval $I\subset(0,\infty)$ when tested against smooth fields compactly supported in time with smooth spatial Fourier support in a compact annulus away from zero.
\end{lemma}
\begin{proof}
By the nonscalar-matrix calculation there is a smooth Fourier test supported away from zero with nonzero pairing against $Q(0)$. The scalar function of $t$ obtained by testing $Q(t)$ is continuous at zero and smooth for positive time. It tends to zero exponentially at infinity because of the annular support of $v$. Its $k$th derivative cannot vanish identically, since that would make the function identically zero for $k=0$ or a polynomial tending to zero for $k\ge1$. Multiplication by a suitable time test finishes the argument.
\end{proof}

\subsection{The distributional defect}
Fix $s,k$. Suppose there were a heat solution $H_tg$ with relative error $O(t^{-1/4-\varepsilon})$ in the first line of \eref{b1} at these orders. Write $z_j$ for its rescaling just as for $w_j$. The norm $\||D|^s\partial_t^k z_j\|_{C(I;L^2)}$ is bounded by \eqref{eq:scaleall} and the relative estimate, by absorbing the error into the left side. Thus
\[
 \||D|^s\partial_t^k(w_j-z_j)\|_{C(I;L^2)}
       =O_I(R_j^{-1/2-2\varepsilon})=o(\epsilon_j).
\]
Since $z_j$ solves the heat equation, we have
\[
 (\partial_t-\Delta)\partial_t^k(w_j-z_j)/\epsilon_j
       =\partial_t^k\mathcal D(w_j\otimes w_j).
\]
Test on the annulus given by the lemma. The first expression tends to zero by duality against the test with multiplier $|D|^{-s}$ and the heat operator transferred to it. On the right, move all $k$ time derivatives and the projected divergence to the test. The transformed test is a Schwartz function of space uniformly on its time support. By \eref{a15}, $w_j\otimes w_j$ tends in $C(I;L^1)$ to $H_t v\otimes H_t v$. The resulting limit is nonzero by choice of the test. This contradiction works for every $s,k$ without changing the original solution.

\subsection{Removing every prescribed further gain}
Now let $\rho(t)>0$ tend to zero. Keep $b_j$ as above but increase the $R_j$ recursively so that $R_j/R_{j-1}\ge\eu^{2j-1}$ and
\[
 \rho(t)\le b_j^2\qquad(t\ge R_j^2/j).
\]
All estimates used to prove \eqref{eq:scaleall} are unchanged. For any fixed positive compact time window, the assumed relative bound $O(t^{-1/4}\rho(t))$ would give $O_I(R_j^{-1/2}b_j^2)=o(\epsilon_j)$ in the preceding argument. This proves \thm{sharp}. Taking, for example, $\rho(t)=1/\log(2+t)$ already rules out every larger exponent for the same solution.

\section[Logarithmic curvature]{Positive logarithmic curvature of the energy}\label{sec:curvature}
We now prove the first half of \thm{hankel}. The relative derivative estimates alone would leave us with the difference of two potentially almost equal terms. Instead we isolate the part of $-\Delta u$ orthogonal to $u$.

\subsection{An estimate for thin shells}
\begin{lemma}\label{lem:curvature}
Put $E=\|u\|_2^2$, $N^2=\|\nabla u\|_2^2/E$ and $Z=(-\Delta-N^2)u$. We claim

\begin{equation*}
\|u\cdot\nabla u\|_2
\le C N^{1/2}\|u\|_2\|Z\|_2 .
\end{equation*}

Here the estimate holds for all nonzero real $H^2$ vector fields.
\end{lemma}
\begin{proof}
Rescale space and amplitude so that $\|u\|_2=\|\nabla u\|_2=1$, hence $N=1$, and put $\mu=\|Z\|_2$. If $\mu\ge1$, then $\|u\|_4\le C$ and $\|\nabla u\|_4\le C(1+\mu)^{3/4}$ by Sobolev interpolation, proving the estimate. For $\mu<1$, outside $1/2<|\xi|<2$ the $H^2$ norm is $O(\mu)$ by the multiplier defining $Z$.

On the annulus use the three-dimensional Stein--Tomas sphere extension inequality $\|\mathcal F^{-1}(f\,d\sigma)\|_4\le C\|f\|_{L^2(d\sigma)}$ for unit sphere area $\sigma$. For completeness split the sphere into finitely many small caps. On each cap the sum of any two vectors has length at least one. The density of $\sigma*\sigma$ there is bounded, since it is $2\pi/|\xi|$ for $0<|\xi|<2$ by polar integration (the dot product of two independent uniform directions is uniform on $[-1,1]$). Cauchy--Schwarz in the convolution on the cap bounds the squared modulus of $f\sigma*f\sigma$ by a constant times $|f|^2\sigma*|f|^2\sigma$. Integrate and apply Plancherel to the square of the extension, then sum the cap bounds.

By dilation the inequality is uniform over radii in the annulus. Integrating in radius, each of the two $L^4$ norms of the field and its gradient on this frequency band is at most

\begin{equation*}
C\int_{1/2}^2\|\widehat u(r\,\cdot)\|_{L^2(S^2)}\,dr
\le C\big(\mu^2\|u\|_2^2+\|Z\|_2^2\big)^{1/2}
\left(\int_{1/2}^2\frac{dr}{\mu^2+(r^2-1)^2}\right)^{1/2}
\le C\sqrt\mu .
\end{equation*}

Here $\mu>0$ since no nonzero $L^2$ transform is supported on a sphere. Hölder gives the normalized bound.

For the scaling, put $U=\|u\|_2$ and $v(x)=N^{-3/2}u(x/N)/U$. Then
\[
 \|v\|_2=\|\nabla v\|_2=1,\qquad
 \|(-\Delta-1)v\|_2=\frac{\|Z\|_2}{N^2 U},
\]
and $\|(v\cdot\nabla)v\|_2=N^{-5/2}U^{-2}\|(u\cdot\nabla)u\|_2$. This proves the claimed estimate.
\end{proof}

The sphere inequality used above is the three-dimensional endpoint in the restriction theorem \cite{Tomas,SteinHA}. Its use on an annulus rather than on a ball gains exactly the factor needed to compare the nonlinear term to the standard deviation of the squared radius. We record the argument's quantitative consequence.

\begin{proposition}\label{prop:curvature}
For any nonzero regular state with finite $H^2$ norm the logarithmic energy curvature satisfies
\[
 \left|\frac{E(\log E)''}{4\|Z\|_2^2}-1\right|
   \le C \|u\|_2^{1/2}\|\nabla u\|_2^{1/2}.
\]
\end{proposition}
\begin{proof}
The ordinary energy equality gives $(\log E)'=-2N^2$. Differentiating the quotient gives $(N^2)'=2\langle Z,\partial_t u\rangle/E$. Since $Z$ is divergence free, the Leray projection drops out in this pairing. Also $\langle Z,\Delta u\rangle=-\|Z\|_2^2$. Thus
\[
 (\log E)''=\frac4E
    \left(\|Z\|_2^2+\langle Z,(u\cdot\nabla)u\rangle\right).
\]
For $u\ne0$ one has $\|Z\|_2>0$, by the nullity of a single Fourier sphere. Apply Lemma~\ref{lem:curvature}.
\end{proof}

The right side in the proposition is $o(t^{-1/4})$ on a nonzero tail by \thm{main}. Therefore $(\log E)''>0$ at every sufficiently late time and $N^2$ is then strictly decreasing. Since $\det\mathcal H_2=E^2(\log E)''$, this proves positive definiteness. The quantitative assertion remains effective no matter how close the instantaneous velocity is to concentration on one sphere.

\section[Hankel obstruction]{A single regular flow with recurrent failure of Hankel positivity}\label{sec:negative}

\subsection{The polynomial test}
\textbf{Claim.} There are arbitrarily small $H^4$ initial data for which the global regular energy $E(t)=\|u(t)\|_2^2$ is completely monotone on no tail. In fact with

\begin{equation*}
P(z)=(z-2)^2(z-6)^2
\end{equation*}

there are arbitrarily late $T$ for which

\begin{equation}\label{eq:b14}
\left.P(-T\partial_t)E(t)\right|_{t=T}<0 .
\end{equation}

Thus even a fixed-size moment matrix can fail positivity arbitrarily late. The polynomial is the square of a polynomial of degree two, so \eref{b14} violates positive semidefiniteness of the matrix $[(-1)^{i+j}E^{(i+j)}(T)]_{0\le i,j\le2}$ after diagonal rescaling. A completely monotone tail would satisfy the opposite inequality at every interior time by Bernstein's theorem applied after translation.

Indeed a translated completely monotone function would have, at each point strictly inside the translated half-line, a finite positive measure representing the entries of every such moment matrix. The rescaling by $T$ amounts to multiplying the $i$th row and column by $T^i$. Thus the polynomial test uses the fixed vector $(12,-8,1)$ in the rescaled matrix. We shall place the heat part near frequencies of squared radii $1,3$ in rescaled variables. The linear contribution is then small because of the two double roots, while a quadratic interaction introduces a mixed rate $5$.

\subsection{A three-frequency interaction}

Take $a=(1,0,0)$, $b=(1/2,\sqrt3/2,0)$, $c=a+b$, $e=(0,0,1)$ and $d=(1,-1/\sqrt3,0)$. At the three positive frequencies prescribe complex vectors $e,d,ie$ respectively and at their negatives the conjugates. Let $\phi$ be real, even, smooth, nonnegative, supported in the unit ball and positive near zero. Form a real solenoidal field $v_\delta$ by summing the six Fourier packets

\begin{equation*}
\delta^{-3/2}\phi((\xi-p)/\delta)\mathbb P(\xi)V_p
\end{equation*}

around the indicated centers $p$ with vectors $V_p$. Every fixed Sobolev norm is uniformly bounded as $\delta\downarrow0$.

Use the tree expansion of \secn{chart} with a factor $\epsilon$ per internal vertex, so the nonlinear term has coefficient $\epsilon$. Its first two terms are $V(t)=H_t v_\delta$ and $\epsilon W(t)$, where $W$ is the single quadratic tree. On evaluating $P(-\partial_t)$ at time one the energy has expansion

\begin{equation}\label{eq:b15}
P(-\partial_t)\|V\|_2^2
+2\epsilon P(-\partial_t)\langle V,W\rangle
+O(\epsilon^2\delta^3).
\end{equation}

The error is uniform in $\delta$. Indeed all input frequencies have bounded magnitude and degree $n$ outputs have magnitude at most $3n$ for small $\delta$. The estimates \eref{b8} and \eref{b4} give a convergent power series with uniform bounds in any fixed finite Sobolev order for small $\epsilon$. Time derivatives through order four follow by repeatedly using the equation, or by the multilinear expansions of \eref{b13} with the nonlinear coefficient included. More precisely $A(v_\delta)=O(\delta^{3/2})$ by the support volumes and distance from zero. Each degree $n$ tree has norm at most $C^n n^{K+1} A(v_\delta)^{n-1}$ in any fixed $H^K$ by \eref{b8}, up to a constant depending on $K$. This bound still holds with an extra fixed polynomial in $n$ after up to four time derivatives. Indeed differentiating at a vertex either multiplies by its output squared frequency, bounded by $9n^2$, or replaces the integral by its integrand. The latter replaces a factor $C/q$ by at most $Cn$, at a cost $O(n)$ since all labels are at most three. Apply the product rule repeatedly, with at most $2n$ choices per derivative, dropping time exponentials on differentiated terms. Thus all terms of total nonlinear order at least two in the energy contribute $O(\epsilon^2\delta^3)$. The first term is $O(\delta^2)$ by the zero multiplicities at twice the two squared radii.

The second coefficient is \textbf{strictly negative} to order $\delta^{3/2}$. We verify its sign. Only the triad $a+b=c$ with its rearrangements and reflection contributes for small $\delta$. For each output $p$ formed by signed inputs $p_1,p_2$ in this triad, write $l=|p|^2$ and $\sigma=|p_1|^2+|p_2|^2$ at the centers. The three values of $l$ are $1,1,3$, and $l+\sigma=5$. For instance the threshold for output $a$ is slightly below $3$, and the backward rule applies there. Either rule gives exactly the same coefficient for the exponential of rate $l+\sigma$ after pairing with the linear output, namely $-1/(\sigma-l)$ times the spatial pairing. The other possible exponential has rate $2l$ and is annihilated at the centers by $P$. To see this, the forward integral before pairing is $(e^{-lt}-e^{-\sigma t})/(\sigma-l)$, and the backward integral is $-e^{-\sigma t}/(\sigma-l)$. None of the denominators vanish on the small contributing supports.

For clarity the entries needed in the sign calculation are collected in Table~\ref{tab:triad}. The spatial coefficient there is denoted by $J_p$.
\begin{table}[htbp]
\centering
\begin{tabular}{cccccc}
\toprule
Output $p$ & Inputs & $l$ & $\sigma$ & $J_p$ & $-J_p/(\sigma-l)$\\
\midrule
$a$ & $c,-b$ & $1$ & $4$ & $1$ & $-1/3$\\
$b$ & $c,-a$ & $1$ & $4$ & $0$ & $0$\\
$c$ & $a,b$ & $3$ & $2$ & $-1$ & $-1$\\
\bottomrule
\end{tabular}
\caption{Each input pair includes both orders. The two signed contributions at the mixed rate reinforce each other.}\label{tab:triad}
\end{table}

Ignoring the common positive Fourier constant, the spatial pairings at the positive centers, including both input orders, are

\begin{equation*}
\operatorname{Re}\left[\overline{V_p}\cdot(-i)\mathbb P(p)
\big(V_{p_1}(p\cdot V_{p_2})+V_{p_2}(p\cdot V_{p_1})\big)\right]
=1,\ 0,\ -1
\end{equation*}

for $a,b,c$ respectively. Indeed the inputs for $a$ are $c,-b$ and those for $c$ are $a,b$. At $b$ both input polarizations are vertical. Reflection gives the same real values. Scaling the two independent packet variables by $\delta$ gives volume $\delta^6$ and amplitude $\delta^{-9/2}$. The common integral is $\int\phi(x)\phi(y)\phi(x+y)\,dx\,dy>0$. By dominated convergence the limit of the second coefficient in \eref{b15} divided by $\delta^{3/2}$ is a positive constant times

\begin{equation*}
-e^{-5}P(5)\left(\frac13+\frac{-1}{-1}\right)<0.
\end{equation*}

The homogeneous exponential term tends to zero in this limit even if the choice of integral changes, since its coefficient is bounded and its polynomial factor tends to zero. Taking $\delta=\epsilon^3$ gives a negative term of order $\epsilon^{11/2}$, strictly larger in magnitude than the other terms.

In fact $\delta^2=\epsilon^6$ and $\epsilon^2\delta^3=\epsilon^{11}$, while $\epsilon\delta^{3/2}=\epsilon^{11/2}$. Consequently for sufficiently small $\epsilon$ the negative sign has a margin bounded below in absolute value by a fixed positive multiple of $\epsilon^{11/2}$. The packet functions are real because the Fourier data at opposite centres are conjugate and $\phi$ and the projection are even.

\subsection{One solution with infinitely many failures}

Choose $R_1$ sufficiently large and $R_{j+1}=R_j^{100}$. Put

\begin{equation*}
b_j=R_j^{-1/10},\qquad \epsilon_j=b_jR_j^{-1/2},\qquad
\delta_j=\epsilon_j^3,\qquad
h(x)=\sum_{j\ge1}b_j R_j^{-3/2}v_{\delta_j}(x/R_j).
\end{equation*}

This is arbitrarily small in $H^4$ as $R_1$ increases. Use $u=U(h,\cdot)$ and rescale to $w_j(t,x)=b_j^{-1}R_j^{3/2}u(R_j^2t,R_jx)$. Its nonlinear coefficient is $\epsilon_j$. By homogeneity of all the decisions and integrals in \eref{b5}, the trees using only leaves from packet family $j$ give exactly the evolution in \eref{b15} with parameters $\epsilon_j,\delta_j$.

We check that all other terms at time one are $o(\epsilon_j^6)$ in any one prescribed Sobolev order $K$, say $K=16$. The estimates here use the original Fourier variables. Multiplying \eref{b8} by $(1+R_j|\xi|)^K$ at time $R_j^2$ costs at most $C_K n^K$ while retaining half the exponential, by \eref{b6}. The change of spatial variables with $L^2$ normalization then costs just $b_j^{-1}$. Terms with at least one leaf from later families cost at most

\begin{equation*}
C_K b_j^{-1}\sum_{i>j} b_i
\end{equation*}

by multilinearity of the convergent envelope estimates, since each original input family has $H^1$ norm $O(b_i)$. This is $o(\epsilon_j^6)$.

For an earlier leaf, the root satisfies $a^2\ge (7/8)^n/(4R_{j-1}^2)$ by following that leaf through its ancestors. For $n\le\log R_j$ the retained exponential is bounded by $\exp(-c R_j^{3/2})$ for large $j$, using $R_{j-1}=R_j^{1/100}$. For $n>\log R_j$ use the geometric tail alone. By increasing $R_1$, the bound after summing trees of degree $n$ and before multiplying by $b_j^{-1}$ is at most $C_K n^K e^{-10n}$, by \eref{b4}, \eref{b8} and the tree count. Both errors are $o(\epsilon_j^6)$ after rescaling.

The energy derivatives at time one through order four are locally Lipschitz functions of the state in $H^{16}$ on bounded sets uniformly for nonlinear coefficient at most one. This follows by the equation and Sobolev multiplication, losing at most two spatial derivatives at each step. Hence \eref{b15} retains its strict sign for $w_j$. Undoing the scaling multiplies the energy by a positive constant and replaces the operator by $P(-R_j^2\partial_t)$ at $T=R_j^2$. This proves \eref{b14}.

To see directly that the scale separation survives the time differentiations, let $v$ be a rescaled state at time one and define $F_0(v)=v$,
\[
 F_{j+1}(v)=\Delta F_j(v)
  +\epsilon\sum_{i=0}^j\binom ji\B(F_i(v),F_{j-i}(v)).
\]
For $0\le j\le4$ these are polynomial maps from $H^{16}$ to $H^{16-2j}$, uniformly Lipschitz on bounded balls for $0\le\epsilon\le1$. This follows inductively from the Banach algebra property at each order used in a product. The energy derivatives are the sums of the corresponding inner products with binomial coefficients. The error from all other packets is therefore $o(\epsilon_j^6)$ even in the polynomial test, as claimed. This proves \thm{hankel}.

\begin{remark}
The two conclusions on energy derivatives are consistent. A negative value of the quadratic form on a moment matrix does not require any individual entry to be negative. In particular, the failure just proved occurs on a tail where the first five alternating derivatives, counting the energy itself, are all positive.
\end{remark}

\appendix
\section[The minimum rule]{An alternative construction for velocity and gradient}\label{sec:min}
The weighted tree calculation was designed to keep arbitrarily high derivative orders on the same analytic chart. There is a shorter choice of time boundary for the two basic norms which illustrates why a near-equality of rates does not cause a loss. It also gives a bound whose repeated factors are measured in the critical Sobolev norm.

In this appendix $U,\mathcal W,\mathcal V$ denote the evolution and the maps of the \emph{minimum rule only}. The resulting profiles are not identified with those of \secn{chart}. The two constructions give heat evolutions that are asymptotically equivalent for a common small datum in the two orders considered here.

\begin{proposition}
For $h\in H^1_\sigma$ of sufficiently small $\dot H^{1/2}$ norm, the minimum rule below defines a continuous global $H^1$ mild solution $U(h,t)$ with datum $\mathcal W(h)$. For $s=0,1$,
\[
 \||D|^s(U(h,t)-H_th)\|_2
   =o(t^{-1/4}) M_s(t;h).
\]
The map $\mathcal W$ is an analytic local diffeomorphism near zero in $H^1_\sigma$. For the smallness in the existence assertion, the remaining $H^1$ norm need not be small.
\end{proposition}

We retain \eref{a2} with the notation $[A]_s$ for the weighted Fourier envelope. The constants are absolute for the orders $s=0,1/2,1$.
\subsection{Trees with mixed time boundaries}

Start with a real solenoidal $h\in H^1$ of small $\dot H^{1/2}$ norm. A leaf counts as its own descendant. For each ordered full binary tree with $n$ leaves use frequencies $\eta_1,\ldots,\eta_n$ at the leaves. Each vertex $v$ carries the sum $\xi_v$ of its descendant frequencies, and we set

\begin{equation*}
\lambda_v=|\xi_v|^2,\qquad m_v=\min_{i\text{ below }v}|\eta_i|^2 .
\end{equation*}

A leaf contributes $e^{-t|\eta_i|^2}\widehat h(\eta_i)$. At each internal vertex apply the Fourier multiplier of $\mathcal D$ to the tensor product of the two child contributions. Call the result $G_v(\tau)$, absorbing Fourier normalization constants. \textbf{Keep the original leaf frequencies fixed} while making the following choice of time integral.

\begin{equation}\label{eq:a3}
V_v(t)=
\begin{cases}
\displaystyle\int_0^t e^{-\lambda_v(t-\tau)}G_v(\tau)\,d\tau,
   & \lambda_v\ge m_v,\\[6pt]
\displaystyle-\int_t^\infty e^{\lambda_v(\tau-t)}G_v(\tau)\,d\tau,
   & \lambda_v<m_v .
\end{cases}
\end{equation}

At the root integrate over $\sum_i\eta_i=\xi$, with ordinary convolution measure. Take the sum over all trees, including the one-leaf term. Denote the resulting velocity by $U(h,t)$.

To justify the construction, for each vertex with $n_v$ leaves set

\begin{equation*}
\omega_v=\max\{m_v,\lambda_v/(2n_v)\}.
\end{equation*}

The absolute value at $v$ is bounded by

\begin{equation}\label{eq:a4}
e^{-t\omega_v}\prod_{w\text{ internal below or at }v}\frac{C}{|\xi_w|}
\prod_{i\text{ below }v}|\widehat h(\eta_i)|.
\end{equation}

In fact if the children have rates $\omega_1,\omega_2$ then their sum is at least $2m_v$ and at least $\lambda_v/(2n_v)$ by weighted Cauchy--Schwarz. Suppress subscripts. In the backward case $2m-\lambda\ge\lambda$, giving the bound after multiplication by $C|\xi|$. In the forward case, after weighting by $e^{\omega t}$ the two scalar rates in the time convolution are $\lambda-\omega$ and $\omega_1+\omega_2-\omega$, both nonnegative. If $\lambda\ge2m$ the first is at least $\lambda/2$. Otherwise $\omega=m$ and the second is at least $m>\lambda/2$. Integrating the faster exponential gives \eref{a4}. Values at zero intermediate frequency may be discarded as null sets.

We need also a bound that resolves the difference between the output rate and the minimum. At the root, keep all factors of \eref{a4} except the exponential and replace that exponential by

\begin{equation}\label{eq:a5}
C e^{-tm}\left(e^{-tm/2}
 +\mathbf 1_{\lambda\ge m}e^{-t(\lambda-m)/2}\right).
\end{equation}

Indeed in the forward integral first factor out $e^{-tm}$. The two remaining rates are $\lambda-m$ and at least $m$. Split both rates in half. One pair of halves contributes at most $e^{-t\min(\lambda-m,m)/2}$ and the remaining integral is at most $4/\lambda$. In the backward case the output already has decay $e^{-2mt}$.

\subsection{Convergence and the equation}

Ignoring the exponential, \eref{a4} integrates to the iterated positive convolution \eref{a2}, with constants exponential in $n$. For any designated leaf, place norm $s$ along its path to the root and norm $1/2$ on every sibling subtree. The bound is

\begin{equation}\label{eq:a6}
C^{n-1}\|h\|_{\dot H^s}\|h\|_{\dot H^{1/2}}^{n-1},
\qquad s=0,1/2,1 .
\end{equation}

There are at most $4^{n-1}$ ordered trees. These estimates control even the Fourier envelope obtained by taking absolute values before frequency integration and then taking the supremum over time. Thus for small $H^1$ data the series converges uniformly in time in $H^1$. Dominated convergence gives continuity. Multilinearity gives an analytic map of $h$ near zero. The same is true on a small $H^4$ ball using the weighted version of \eref{a2}.

For every fixed choice of frequencies both lines of \eref{a3} satisfy

\begin{equation*}
V_v(t)=e^{-\lambda_v t}V_v(0)+\int_0^t e^{-\lambda_v(t-\tau)}G_v(\tau)\,d\tau .
\end{equation*}

Once this identity is used at the root, the forward integral has no decision depending on the descendant frequencies. Summing the child pairs therefore gives precisely the ordinary mild equation for $U$ with datum

\begin{equation*}
\mathcal W(h)=U(h,0)=h+O(\|h\|_{H^1}^2).
\end{equation*}

All rearrangements in the finite forward integral are legitimate by the absolute envelopes and \eref{a2}, or first for frequency truncations and then by domination. The even frequency tests in \eref{a3} preserve reality, and the projection preserves solenoidality. The analytic inverse function theorem gives a local analytic diffeomorphism $\mathcal W$ at zero in $H^1_\sigma$ and separately in $H^4_\sigma$. The two maps agree on their common small domain. We use $\mathcal V$ for the inverse.

The constructed mild solution is the regular $H^1$ flow. For local uniqueness, the convection term from two $H^1$ fields is bounded in $L^{3/2}$ by Hölder, hence in $\dot H^{-1/2}$. The heat estimate into $H^1$ on short intervals costs at most $C(t-\tau)^{-3/4}$, an integrable kernel. This proves the usual local contraction and continuation. Smoothness at positive times also follows from \eref{a4} since $|\xi|^k e^{-t|\xi|^2/(2n)}\le C_k(n/t)^{k/2}$, and any fixed polynomial in $n$ is absorbed by the convergent series on a smaller ball.

\section[Minimum-rule estimates]{The relative estimate for the minimum rule}\label{sec:minrate}
Put $M_s(t)=\|H_t h\|_{\dot H^s}$ and $b=\|h\|_{\dot H^{1/2}}$. For every tree with $n\ge2$ leaves we prove the bound

\begin{equation}\label{eq:a7}
C^n n\,t^{-1/4} M_s(t)\|h\|_2 b^{n-2},
\qquad s=0,1,
\end{equation}

for its $\dot H^s$ norm. For each fixed tree and fixed $h\ne0$ its norm is in fact $o(t^{-1/4}M_s(t))$. All constants are independent of the positions of the frequencies in the data.

Partition by a leaf attaining the minimum $m$, breaking ties by order. Assign $e^{-tm}$ to that leaf, replacing its envelope by $A_t(\eta)=e^{-t|\eta|^2}|\widehat h(\eta)|$. Except where explicitly retained, restrictions on the other frequencies can now be dropped in the positive majorant. We give the estimates for one designated leaf.

\subsection{Low frequencies of the minimum}

In the resulting iterated majorant, if the designated frequency has magnitude in $[r,2r)$, the subtree at its first parent has norm $s$ bounded by

\begin{equation}\label{eq:a8}
C^{n'}r^{1/2}[\mathbf1_{[r,2r)}(|\cdot|)A_t]_s
\,\|h\|_2 b^{n'-2},
\end{equation}

where $n'$ counts the leaves of that subtree. For $s=0$ put the sibling in norm zero and the designated leaf in norm $1/2$ in \eref{a2}. For $s=1$ the multiplier $|\xi|^{-1}$ cancels the derivative. Use Young's inequality with the leaf in Fourier $L^1$ and the sibling in Fourier $L^2$. The leaf's $L^1$ norm is bounded by $Cr^{1/2}$ times its norm one by Cauchy--Schwarz. In both cases propagate \eref{a8} to the root by \eref{a2}, with norm $1/2$ on every further sibling.

For $tm\le1$ sum \eref{a8} over dyadic annuli meeting the ball of radius $t^{-1/2}$, keeping the cutoff in the last annulus and using Cauchy--Schwarz. The squared weights sum to $O(t^{-1/2})$. For the first term of \eref{a5} the same argument on all scales uses

\begin{equation*}
\sum_{r\ \mathrm{dyadic}} r e^{-tr^2}\lesssim t^{-1/2}.
\end{equation*}

This proves \eref{a7} for both contributions. On $tm\ge M$ the first term of \eref{a5} even gives a constant tending to zero as $M\to\infty$ after the factor $t^{-1/4}$ is removed, by the Gaussian tail of the same dyadic sum.

\subsection{The forward boundary near equal rates}

For the second term of \eref{a5} it remains to treat $tm\ge1$. Put

\begin{equation*}
j\le tm<j+1,\qquad k\le t\lambda<k+1,
\qquad k\ge j\ge1,
\end{equation*}

and let $a_j$ be the norm $s$ of $A_t$ on this input shell. Thus $\sum a_j^2\le M_s(t)^2$. Use norm zero on each root child, taking the designated leaf in norm zero on its shell and one leaf of the opposite child in norm zero. Bound their convolution pointwise by Cauchy--Schwarz. Before the final root multiplier this costs at most

\begin{equation*}
C^n(t/j)^{s/2}a_j\,\|h\|_2 b^{n-2}.
\end{equation*}

On the output shell the $L^2$ norm of $|\xi|^{-1}$ is bounded by $Ct^{-1/4}k^{-1/4}$ by radial integration. Restoring the derivative and \eref{a5}, the contribution in norm $s$ to shell $k$ is bounded by

\begin{equation*}
C^n t^{-1/4}\|h\|_2 b^{n-2}
\, k^{-1/4}
\sum_{j=1}^k e^{-(k-j)/2}
\left(\frac{k+1}{j}\right)^{s/2}a_j .
\end{equation*}

Since $(k+1)/j\le k-j+2$, this has the required square sum by discrete Young's inequality. On $tm\ge M$ with integer $M\ge1$ we gain $M^{-1/4}$ from the output factor. Combining all parts and summing over the designated leaf proves \eref{a7}.

\subsection{Vanishing of the normalized error for each fixed tree}

The preceding tail bounds allow restriction to $tm\le M$ for fixed large $M$. On this range we can use \eref{a8} alone, with constant depending on $M$. By \eref{a4} we may further restrict to $t\lambda\le L$ with arbitrarily small loss for fixed $n,M$ and sufficiently large $L$. Indeed on the complement, after assigning $e^{-tm}$ to the leaf, the remaining factor is at most $e^{M-L/(2n)}$.

Let $B$ denote the time-independent positive convolution envelope of the root child opposite the designated leaf. It has finite norms zero and $1/2$ by \eref{a6}. If the designated leaf is itself a root child, then the sibling frequency must have magnitude at most $(\sqrt M+\sqrt L)/\sqrt t$. Apply \eref{a8} with $[B]_0$ restricted to this shrinking ball. It tends to zero.

Otherwise the child containing the designated leaf already has the gain \eref{a8} after summing its dyadic annuli, in norm $s$. For sibling frequencies smaller than $\rho$ use \eref{a2} with $[\mathbf1_{|\xi|<\rho}B]_{1/2}$, arbitrarily small as $\rho\downarrow0$. For sibling frequencies at least $\rho$, once $t$ is large the designated child has frequency at least $\rho/2$ because the output has magnitude at most $\sqrt{L/t}$. Its norm zero on this range is bounded by $(2/\rho)^s$ times its norm $s$ for $s=0,1$. Cauchy--Schwarz bounds the convolution pointwise, and the final multiplier in norm $s$ costs an additional

\begin{equation*}
\left\|\mathbf1_{|\xi|\le\sqrt{L/t}}|\xi|^{s-1}\right\|_2
=O_{L,s}(t^{-1/4-s/2}).
\end{equation*}

First choosing $M,L$, then $\rho$, and finally taking $t$ large proves the fixed-tree assertion. Summability in \eref{a7} now gives

\begin{equation}\label{eq:a9}
\|U(h,t)-H_t h\|_{\dot H^s}
=o(t^{-1/4}) M_s(t),\qquad s=0,1 .
\end{equation}

The use of shells of width $1/t$ in \textbf{squared} frequency is what permits comparison against $M_s(t)$ at the same time. Replacing it by $M_s(t/2)$ would lose the relative conclusion for rapidly decaying data.

This proves the proposition of Appendix~\ref{sec:min}. For a velocity $f$ in the common inverse neighborhoods of the two changes of data, let $h_1,h_2$ be the respective profile variables. Both flows have the same physical datum and hence agree by uniqueness. If $f\ne0$, for each $s=0,1$ we have
\[
 \frac{M_s(t;h_i)}{\||D|^s S_t f\|_2}\ \longrightarrow\ 1,\qquad
 \frac{\||D|^s H_t(h_1-h_2)\|_2}{\||D|^s S_t f\|_2}
       =o(t^{-1/4}).
\]
The common endpoint of the two spectra follows from the logarithmic limits. The argument gives no equality of the Fourier transforms on an entire ball and uses neither change of variable as a conjugacy.

\subsection{A quadratic distinction between the two maps}

The absence of an equality statement about $h_1,h_2$ is essential. One can see the difference without tracking any high order terms.

\begin{proposition}
There are arbitrarily small real $H^1_\sigma$ initial data whose two profile variables differ on a set of positive Fourier measure.
\end{proposition}

\begin{proof}
It suffices to separate the quadratic coefficients of the maps from profile to velocity at time zero. Both analytic maps have derivative the identity, so their local inverses have the negatives of the respective quadratic coefficients. Choose two input frequencies
\[
 a=(1,0,0),\qquad b=(-1,\sqrt3,0),\qquad c=a+b.
\]
At this pair the two input labels are $r=2,q=1$. The output rate lies strictly between the cutoffs,
\[
 m=1 < |c|^2=3 < \theta=4-\frac3{16}.
\]
For the minimum rule the quadratic output at zero is therefore zero. For the weighted rule its scalar time factor is
\[
 -\int_0^\infty \exp\big(-\tau(|a|^2+|b|^2-|c|^2)\big)\dif\tau
 =-\frac12 .
\]
The multiplier survives symmetrization. Indeed take $p=e_3$, $d=(\sqrt3,1,0)$, so $p\perp a$ and $d\perp b$. Up to a nonzero constant and a factor of $i$, the sum from the two orderings has vector part
\[
 \mathbb P(c)\big(p(c\cdot d)+d(c\cdot p)\big)=\sqrt3\,e_3 .
\]
To justify this test in $H^1$, center copies of a nonnegative smooth even bump, positive near its center, in small balls at $\pm a,\pm b$. Multiply the first pair by $\mathbb P(\eta)p$ and the second by $\mathbb P(\eta)d$ at input frequency $\eta$. Their sum is real and even, hence is the Fourier transform of a real solenoidal Schwartz field $w$. Only the pair near $a,b$ and its transposition contribute near $c$. On sufficiently small balls both rate inequalities persist. The third component of the symmetrized symbol after division by $i$ has a strict constant sign by continuity, including its nonvanishing time factor. The convolution is therefore nonzero on a neighborhood of $c$ for the weighted rule and vanishes there for the minimum rule. Testing the two inverse maps on $\varepsilon w$ now gives the assertion, since their remainders have $H^1$ norm $O(|\varepsilon|^3)$.
\end{proof}

This comparison concerns exact recovery at a fixed frequency. The relative error estimates instead identify a common leading heat evolution, even though there is freedom to change the profile at frequencies which are asymptotically negligible.

\clearpage\phantomsection

\end{document}